\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,62,102}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Fixed-function quantum direct sum fails for total Boolean functions},
  pdfauthor={Shiwei Chen},
  pdfsubject={Quantum communication complexity, direct sum, and quantum information complexity},
  pdfkeywords={quantum communication complexity, entanglement-assisted communication, direct sum, strong direct product, quantum information complexity, total Boolean functions}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\pP}{\mathsf{P}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\QIC}{\operatorname{QIC}}
\newcommand{\sign}{\operatorname{sign}}
\newcommand{\lift}{\operatorname{lift}}
\newcommand{\priv}{\mathrm{priv}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\rms}{\mathrm{rms}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\braket}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title{\bfseries\LARGE Fixed-function quantum direct sum fails for\\
total Boolean functions}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \small \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every $\alpha > 0$ we construct a finite total Boolean function $f$
such that, with $f$ fixed before the block length $N$ grows, all
sufficiently large blocks $f^N$ can be computed on every input vector
with vanishing whole-vector error and worst-case classical private-coin
communication below $\alpha N Q^*_{1/3}(f)$. Here $Q^*_{1/3}(f)$
denotes the two-party interactive quantum communication complexity of
one copy with prior entanglement and unrestricted interaction. Thus
both the entanglement-assisted and unassisted fixed-function
whole-vector quantum direct sum conjectures fail for total Boolean
functions, as do the corresponding universal strong direct product
inequalities at the single-copy communication scale. The same function
admits a single exact classical-input protocol whose zero-error quantum
information cost is below $\alpha Q^*_{1/3}(f)$ simultaneously under
every input distribution, refuting universal prior-free linear
compression of zero-error quantum information.

The family consists of marked first-difference Ramsey arrays. Two
obstacles govern the entanglement-assisted lower bound: transferring
trace-norm sensitivity across a shared string prefix without naming a
player's earlier marker pools, and charging protocol errors across
arbitrary recursion depth $T$ without losing a factor depending on $T$.
We resolve the first via a capped semidefinite trace-norm surrogate
evaluated on independent empirical marker lists and homogenized by
finite hypergraph Ramsey's theorem, and the second via deep isometric
conditioning combined with a weighted lexicographic induction on a
linear signed amplitude functional.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Is there an absolute constant $\gamma > 0$ such that solving $N$
independent copies of any finite total Boolean function requires at
least $\gamma N$ times the quantum communication of one copy? Write
$Q_{1/3}(f)$ for the worst-case two-party interactive quantum
communication complexity of $f$ at error at most $1/3$, and
$Q^*_{1/3}(f)$ for the analogous complexity when Alice and Bob share
prior entanglement. The fixed-function whole-vector direct sum question
asks whether there exists an absolute constant $\gamma > 0$ such that
every finite total Boolean function $f\colon\cX\times\cY\to\{0,1\}$
satisfies
\begin{equation}\label{eq:qds}
  \liminf_{N\to\infty}\frac{Q^*_{1/3}(f^N)}{N}\ \ge\ \gamma\,Q^*_{1/3}(f)
\end{equation}
(or the unassisted analogue with $Q_{1/3}$), where $f^N$ requires all
$N$ output bits to be simultaneously correct on every input vector, and
the onset in $N$ may depend arbitrarily on $f$.

A companion question compares interactive quantum communication against
prior-free quantum information complexity. By Touchette's amortized
compression theorem~\cite[Theorem~2 and Section~6.5]{Touchette}, for a
specified quantum channel, a fixed input state, and a positive error
parameter, the amortized quantum communication cost equals the
half-normalized quantum information cost. For classical inputs, Anshu,
Touchette, Yao and Yu~\cite{ATYY} constructed a distribution-dependent
exponential separation between distributional quantum communication and
classical information cost, while Braverman, Garg, Ko, Mao and
Touchette~\cite[Theorem~5.7 and Corollary~5.8]{BGKMT} bounded quantum
information complexity from below by generalized discrepancy and
deduced an exponential upper bound on communication in terms of
information. In the classical setting, the fixed-function whole-vector
direct sum inequality and prior-free zero-error internal information
compression were recently refuted for total Boolean
functions~\cite{ChenFixed}. Because quantum communication can be
exponentially smaller than randomized communication even on total
Boolean functions~\cite{Gavinsky}, a classical single-copy lower bound
does not transfer to $Q^*_{1/3}(f)$, and because generalized discrepancy
itself lower bounds quantum information~\cite{BGKMT}, no direct
discrepancy argument can separate $Q^*_{1/3}(f)$ from $\QIC_0(f)$.

In this paper we prove that~\eqref{eq:qds}, its unassisted analogue,
universal strong direct products at the single-copy scale, and
prior-free zero-error quantum information compression all fail for
finite total Boolean functions. On the counterexample family $f_c$,
even a \emph{classical} private-coin block protocol beats the
\emph{entanglement-assisted} single-copy quantum cost by a factor
$\Omega(c/\log c)$.

\subsection{Communication and information models}\label{sec:models}

All communication costs are measured in bits or qubits, and all
logarithms are base $2$ except where $\ln$ is written explicitly. A
function $f\colon\cX\times\cY\to\{0,1\}$ is \emph{total} if every pair
$(x,y)\in\cX\times\cY$ is a legal input; we assume $\cX$ and $\cY$ are
finite.

In the standard interactive two-party quantum model (Yao/Cleve--Buhrman),
a $q$-qubit protocol has a prescribed public message schedule of $q$
single-qubit transmissions between Alice and Bob, alternating arbitrarily
with local quantum operations on private workspaces of finite dimension.
In the unassisted model $Q_\varepsilon(f)$ the players start from a
product state; in the entanglement-assisted model $Q^*_\varepsilon(f)$
they may share an arbitrary bipartite entangled state (including in an
infinite-dimensional tensor-product Hilbert space, reduced to finite
dimension in Section~\ref{sec:lb}). At the end of the protocol Bob
measures a designated output qubit and outputs a bit; the worst-case
error must be at most $\varepsilon$ on every $(x,y)\in\cX\times\cY$.
For $N$ copies $f^N\colon\cX^N\times\cY^N\to\{0,1\}^N$, Bob outputs a
vector in $\{0,1\}^N$ and error is the worst-input probability that at
least one coordinate differs from $f^N(\mathbf{x},\mathbf{y})$. We write
$R^{\priv}_\varepsilon$ for classical worst-case private-coin
communication (zero shared randomness, capped on every input and every
random tape). For a fixed sequence $\varepsilon_N \to 0$ (explicitly
$\varepsilon_N = 1/N$ for all sufficiently large $N$, and $0$ earlier),
we abbreviate $R^{\priv}_{\varepsilon_N}(f^N)$, $Q_{\varepsilon_N}(f^N)$,
and $Q^*_{\varepsilon_N}(f^N)$ by $R^{\priv}_{o(1)}(f^N)$,
$Q_{o(1)}(f^N)$, and $Q^*_{o(1)}(f^N)$.

For a classical deterministic protocol $\Pi$ with transcript $\tau$ on
$(\mathsf{X},\mathsf{Y})\sim\mu$, the classical internal information
cost is
\[
  \IC_\mu(\Pi) = I_\mu(\mathsf{X};\tau\mid\mathsf{Y})
               + I_\mu(\mathsf{Y};\tau\mid\mathsf{X}).
\]
For classical-input quantum information complexity, we follow the arXiv
numbering of Braverman, Garg, Ko, Mao and
Touchette~\cite[Definitions~3.5, 3.6, 4.1 and~4.2]{BGKMT} and
Touchette~\cite{Touchette}. Given a classical prior $\mu$ on
$\cX\times\cY$, purify $\mu$ with a reference register $R$ holding a
copy of $(x,y)$. For a finite-dimensional coherent quantum protocol
$\Pi^{\mathrm{coh}}$ with prescribed single-qubit message registers
$C_1,\dots,C_q$, let $B'_t$ (respectively $A'_t$) denote Bob's
(respectively Alice's) registers just before receiving $C_t$. In the
unnormalized sum convention of Lauri\`ere and Touchette~\cite{LT},
\[
  \QIC^{\mathrm{sum}}_\mu(\Pi^{\mathrm{coh}})
  = \sum_{t\in\mathrm{A\to B}} I(C_t;R\mid B'_t)
  + \sum_{t\in\mathrm{B\to A}} I(C_t;R\mid A'_t),
\]
where $I(C;R\mid B)=S(CB)+S(BR)-S(B)-S(CBR)$ is the von Neumann
conditional mutual information. The half-normalized convention of
\cite{BGKMT,Touchette} is
$\QIC_\mu(\Pi^{\mathrm{coh}})=\tfrac12\QIC^{\mathrm{sum}}_\mu(\Pi^{\mathrm{coh}})$.
Write
\[
  \QIC_0(f) = \inf_{\Pi^{\mathrm{coh}}}\sup_{\mu}\QIC^{\mathrm{sum}}_\mu(\Pi^{\mathrm{coh}}),
\]
where the infimum ranges over finite-dimensional exact classical-input
protocols computing $f$ with zero error on every $(x,y)\in\cX\times\cY$
(hence $\QIC_0(f)$ also upper bounds the opposite quantifier order
$\sup_\mu\inf_{\Pi^{\mathrm{coh}}}$, the half-normalized and
bounded-error variants, and any enlargement to infinite-dimensional
workspaces).

\subsection{Main theorem and corollaries}\label{sec:main}

\begin{theorem}[Fixed-function quantum direct sum separation]\label{thm:main}
For every power of two $c\ge 1024$, set
\[
  m = c^{40}, \qquad B = c^8.
\]
There is a finite threshold $n_0(c)$ depending only on $c$ such that
for every integer $n\ge n_0(c)$ and $T = \ceil{\log(n+1)} \ge 4c$, the
explicit finite total Boolean function
$f_c = f_{c,n}\colon\cX_T\times\cY_T\to\{0,1\}$ of
Section~\ref{sec:def} admits a deterministic exact protocol $\Pi_c$
with coherent implementation $\Pi_c^{\mathrm{coh}}$ such that:
\begin{align}
  Q^*_{1/3}(f_c) &\ge \frac{cT}{16}, \label{eq:main-lb}\\
  \sup_{\mu}\IC_\mu(\Pi_c)\ \le\ 120\,T\log c, \qquad
  \sup_{\mu}\QIC^{\mathrm{sum}}_\mu(\Pi_c^{\mathrm{coh}}) &\le 120\,T\log c, \label{eq:main-qic}\\
  \limsup_{N\to\infty}\frac{R^{\priv}_{o(1)}(f_c^N)}{N}
  &\le 120\,T\log c. \label{eq:main-batch}
\end{align}
In particular $\QIC_0(f_c)\le 120\,T\log c$, and in the half-normalized
convention $\QIC_\mu(\Pi_c^{\mathrm{coh}})\le 60\,T\log c$ for every
prior $\mu$. Moreover, in the prescribed-schedule quantum model,
\begin{equation}\label{eq:main-qbatch}
  \limsup_{N\to\infty}\frac{Q^*_{o(1)}(f_c^N)}{N}
  \le \limsup_{N\to\infty}\frac{Q_{o(1)}(f_c^N)}{N}
  \le 240\,T\log c.
\end{equation}
\end{theorem}

The construction $f_{c,n}$, the local transcript support bound, and the
classical batching idea are inherited from~\cite{ChenFixed}, with the
string length $n$ taken above the quantum threshold $n_0(c)$ of
Lemma~\ref{lem:short}. Because $f_c$ is fixed before $N\to\infty$ and
$T$ cancels completely in the ratio of~\eqref{eq:main-batch}--\eqref{eq:main-qbatch}
to~\eqref{eq:main-lb}, Theorem~\ref{thm:main} yields three immediate
refutations.

\begin{corollary}[Disproof of fixed-function quantum direct sum]\label{cor:ds}
For every $\alpha > 0$, choosing a power of two $c\ge 1024$ with
$3840(\log c)/c < \alpha$ and fixing $f = f_c$ gives
\[
  \limsup_{N\to\infty}\frac{R^{\priv}_{o(1)}(f^N)}{N\,Q^*_{1/3}(f)}
  \le \frac{1920\log c}{c} < \alpha,
\]
and likewise
\[
  \limsup_{N\to\infty}\frac{Q^*_{o(1)}(f^N)}{N\,Q^*_{1/3}(f)}
  \le \frac{3840\log c}{c} < \alpha,
  \qquad
  \limsup_{N\to\infty}\frac{Q_{o(1)}(f^N)}{N\,Q_{1/3}(f)}
  \le \frac{3840\log c}{c} < \alpha.
\]
Hence there is no universal constant $\gamma > 0$ for which the
fixed-function whole-vector direct sum inequality holds in $Q^*$ or $Q$,
even when $f^N$ must succeed with probability $1-o(1)$ on every input
vector.
\end{corollary}

\begin{corollary}[Disproof of single-copy-scale strong direct product]\label{cor:sdp}
For every $\alpha > 0$ there is a finite total Boolean function $f$
such that for all sufficiently large $N$, $f^N$ can be computed on
every input vector with success probability $1-o(1)$ using strictly
fewer than $\alpha N Q^*_{1/3}(f)$ classical private-coin bits (and
strictly fewer than $\alpha N Q^*_{1/3}(f)$ unassisted qubits). Thus
no universal strong direct product theorem can force exponentially small
success below a fixed universal fraction of $N Q^*_{1/3}(f)$ or
$N Q_{1/3}(f)$.
\end{corollary}

\begin{corollary}[Disproof of prior-free zero-error QIC compression]\label{cor:qic}
For every $\alpha > 0$ and every constant $C_0 \ge 0$, there is a
finite total Boolean function $f$ satisfying
\[
  Q^*_{1/3}(f) > \alpha^{-1}\QIC_0(f) + C_0.
\]
In particular, prior-free zero-error (and hence bounded-error) quantum
information complexity cannot be compressed linearly to interactive
quantum communication with universal constants.
\end{corollary}

The quantifier order in Corollary~\ref{cor:ds}---choosing $f$ for a
prescribed ratio $\alpha$, then letting $N\to\infty$---is optimal:
Proposition~\ref{prop:nonconst} in Section~\ref{sec:conseq} shows that
for any fixed function $f$ with a nonconstant column, achieving success
probability $2/3$ on $f^N$ requires at least $N/4 - O(1)$ qubits even
with unbounded entanglement, so no single nontrivial function can have
zero asymptotic rate.

\subsection{Related work and proof architecture}\label{sec:overview}

In contrast to interactive protocols, one-way entanglement-assisted
communication obeys direct-sum and direct-product laws even for general
relations~\cite{AJMSY,JK}, and recent work compares one-way assisted
versus unassisted costs on total Boolean functions~\cite{AKLN}.
Separately, Baumann~\cite{Baumann} proved tight direct-sum bounds for
multi-instance hidden matching with a shared Alice input from one
quantum message. Interactive quantum direct-product theorems are known
at the generalized-discrepancy benchmark~\cite{Sherstov}, and
bounded-round quantum direct sums have been established for disjointness
under per-coordinate correctness~\cite[Theorem~1.3]{YZ26}. For
single-copy tasks, Anshu, Touchette, Yao and Yu~\cite{ATYY} introduced
change-of-input techniques for symmetric pointer jumping, Sinha and
de~Wolf~\cite{SdW} and Anshu, Boddu and Touchette~\cite[Theorem~5]{ABT}
analyzed the Sink composed with XOR function, and Anshu et~al.~\cite{ABJNT}
developed one-shot state redistribution via Markov-chain proximity. On
the classical side, Suruga~\cite{Suruga26a,Suruga26b} connected
zero-error internal information and expected amortized communication
(followed by a global-success threshold for parallel repetition), Gao,
Yao and Zhou~\cite{GYZ} proved almost-tight classical interactive
compression with a logarithmic loss in the copy count for its direct-sum
corollary, and~\cite{ChenFixed} established classical fixed-function
whole-vector direct sum disproofs via two constructions (deterministic
marked first-difference arrays and private-pivot affine-subspace
intersection OR). Retaining the marked-array family from~\cite{ChenFixed},
we prove a self-contained single-copy lower bound in the prescribed-schedule
entanglement-assisted model that holds for arbitrary coherent search and
unrestricted interaction.

\paragraph{Why the quantum lower bound requires new machinery.}
In a single copy of $f_c$, Alice and Bob hold $m$-element sorted marker
lists $A, D\subset [n]$, binary strings $X,Y\in\{0,1\}^n$, digits
$a,b\in[B]$, and arrays $W,V$ of depth-$(T-1)$ subinstances indexed by
$[m]\times[B]$. They locate the first index $i$ where $X_i\ne Y_i$; if
$A_j=D_j=i$ for some shared rank $j$, they recurse on $(W_{j,b},V_{j,a})$,
and otherwise return $0$. A deterministic protocol scans bit by bit and
recursively follows valid matches; with either player's full input
fixed, a rejecting position is paid at most once, bounding the local
support of terminal transcripts by $M\le 4(n+1)(m+1)(mB)^T$ and hence
$\log M\le 60T\log c$.

For a quantum protocol with prior entanglement, classical transcript
conditioning fails because states evolve coherently across branches,
and a classical resampling argument would require access to a transcript
that a general quantum protocol need never generate. Moreover, $T$
can exceed any polynomial in $c$, so any proof that pays a fixed
per-level error $\varepsilon(c)$ at each of the $T$ levels collapses.
We overcome both barriers through six interlocking steps:
\begin{enumerate}
\item \emph{Product contractions and reveal budget (Section~\ref{sec:elem}):}
  The state after $t$ transmitted qubits is written as
  $L(A(x)\otimes C(y))\ket{\psi}$ with $L=2^{2t}$ and contractions
  $A(x),C(y)$ (equation~\eqref{eq:prodrep}). Using the integral
  representation of $\ln U$ and the Hessian of $\Tr(U\ln U)$, revealing
  independent Alice inputs in arbitrary groups incurs total expected
  squared trace-norm change at most $4\ln L\le 8c$ independent of
  Hilbert-space dimension (Lemma~\ref{lem:reveal}).
\item \emph{Capped trace-norm surrogate and empirical lists
  (Section~\ref{sec:surrogate}):} To transfer trace-norm sensitivity from
  a short common prefix $u_0$ to a later cut $q_j$, we replace the
  exact optimizer $S^{-1/2}|S^{1/2}PS^{1/2}|S^{-1/2}$ (which assumes
  $S\succ 0$ and lacks a dimension-independent uniform norm cap) by a
  canonical operator $X(P,S)$ with $0\preceq X\preceq (H_0+1)I$
  (Lemma~\ref{lem:surrogate}), evaluated on an empirical average
  $\widehat S$ over $r$ independent auxiliary Bob lists. The resulting
  test depends on no pool of Bob's earlier markers.
\item \emph{Finite hypergraph Ramsey prefix transfer and minimax
  (Section~\ref{sec:short}):} Homogenizing squared projected
  Hilbert--Schmidt norms of $F D_0$ and $G D_0$ over finite tuples of
  time indices via finite Ramsey's theorem ensures that shifting the
  prefix across each gap between Bob's actual markers changes the
  pairing by at most $\kappa$. Compact-simplex minimax then yields one
  universal law on designs bounding every $c$-qubit block simultaneously
  (Lemma~\ref{lem:short}).
\item \emph{Coupled hard law and one-layer decoupling (Section~\ref{sec:layer}):}
  Tying the rank-$j$ markers to a uniform position $i$ with common bits
  before $i$ and opposite bits at $i$ preserves both marginals. A
  five-term unitary commutation recursion yields
  $F(x',y')=(U_{x'}\otimes V_{y'})\chi + E(x',y')$ with $\|E\|_{L^2}\le c^{-6}$
  and product prefactor $2(2^{2c}+1)$ (Lemma~\ref{lem:layer}), building
  on the change-of-input framework of~\cite{ATYY}.
\item \emph{Deep isometric conditioning (Section~\ref{sec:deep}):}
  Conditioning $r$ levels down an arbitrary product vector
  $M_0(A(x)\otimes C(y))\ket{\psi}$ replaces it by a local isometric
  start $(U_{x'}\otimes V_{y'})\chi_{\lambda_r}$ within root-mean-square
  error $2M_0\beta^{-r}$, where $\beta = B^{1/4} = c^2$, using orthogonal
  subtree projections and the fact that the opposite digit keeps the
  selected path probability at most $B^{-r}$ even given the entire local
  tree (Lemma~\ref{lem:deep}).
\item \emph{Weighted lexicographic induction and reversal
  (Sections~\ref{sec:charge}--\ref{sec:lb}):} We evaluate a linear
  signed amplitude functional $\cL_{d,h}(F)$ rather than squaring error
  vectors. Telescoping deep isometric approximations across depths
  charges the initial product prefactor $M$ only once in $z^k$, while
  consecutive isometric differences enjoy a fresh prefactor budget $6p$.
  This closes a depth-free induction proving $|\cL_{d,h}(F)|\le p g^h z^{-d}$
  (Theorem~\ref{thm:charge}). Reversing a $q$-qubit protocol around a
  phase kickback $(-1)^{\text{out}}$ gives a $2q$-qubit sign-corrected
  overlap at least $1/3$, contradicting $g^h z^{-T}\le 1/4$ whenever
  $q<cT/16$.
\end{enumerate}

Section~\ref{sec:upper} completes Theorem~\ref{thm:main} and its
corollaries with self-contained proofs of the QIC bound, the capped
private-coin whole-vector simulator, and the fixed-function rate
floor. Section~\ref{sec:checks} records three sharp structural
examples testing the proof hypotheses and summarizes the standalone
exact finite checks.

\section{The marked first-difference array family}\label{sec:def}

Fix a power of two $c\ge 1024$ and put $m=c^{40}$ and $B=c^8$. Let
$n\ge m$ be a finite integer and let $T=\ceil{\log(n+1)}\ge 4c$. We
define the depth-$d$ input sets $\cX_d,\cY_d$ and total Boolean
functions $f^{[d]}\colon\cX_d\times\cY_d\to\{0,1\}$ inductively for
all integers $d\ge 0$:
\begin{itemize}
\item \emph{Depth $0$:} $\cX_0=\{0,1\}$, $\cY_0=\{\bot\}$, and
  $f^{[0]}(x,\bot)=x$.
\item \emph{Depth $d>0$:} An input $x=(A,X,a,W)\in\cX_d$ consists of a
  strictly increasing list $A=(A_1<\dots<A_m)$ of elements of
  $[n]=\{1,\dots,n\}$, a binary string $X\in\{0,1\}^n$, a digit
  $a\in[B]$, and an array $W=(W_{j,b})_{(j,b)\in[m]\times[B]}$ with each
  $W_{j,b}\in\cX_{d-1}$. Symmetrically, an input $y=(D,Y,b,V)\in\cY_d$
  consists of $D=(D_1<\dots<D_m)$ in $[n]$, $Y\in\{0,1\}^n$, $b\in[B]$,
  and $V=(V_{j,a})_{(j,a)\in[m]\times[B]}$ with each $V_{j,a}\in\cY_{d-1}$.
\end{itemize}
For $d>0$ and $(x,y)\in\cX_d\times\cY_d$, let $i\in[n]$ be the least
index such that $X_i\ne Y_i$, if one exists. If $X=Y$, or if there is no
rank $j\in[m]$ such that $A_j=D_j=i$, define $f^{[d]}(x,y)=0$.
Otherwise, since $A$ and $D$ are strictly increasing, the common rank
$j$ is unique, and we define
\begin{equation}\label{eq:rec}
  f^{[d]}(x,y) = f^{[d-1]}(W_{j,b}, V_{j,a}).
\end{equation}
We set $f_c = f_{c,n} = f^{[T]}$ and write
$s_d(x,y)=(-1)^{f^{[d]}(x,y)}\in\{\pm 1\}$ for the signed output at any
depth $d\ge 0$. Since $f_c$ is defined on the entire Cartesian product
$\cX_T\times\cY_T$, it is a finite total Boolean function; if binary
string encodings are preferred, unused bit strings may be mapped locally
to a fixed default element of $\cX_T$ or $\cY_T$.

\begin{lemma}[Local transcript support]\label{lem:support}
There is a deterministic exact protocol $\Pi_c$ computing $f_c$ such
that, for every fixed Alice input $x\in\cX_T$ (and symmetrically for
every fixed Bob input $y\in\cY_T$), the set of terminal transcripts
compatible with $x$ has cardinality at most
\begin{equation}\label{eq:Mbound}
  M = 2(mB)^T + (n+1)(m+1)\sum_{j=0}^{T-1}(mB)^j
    \le 4(n+1)(m+1)(mB)^T,
\end{equation}
and satisfies $\log M \le 60\,T\log c$.
\end{lemma}
\begin{proof}
At each depth $d>0$, Alice sends $X_1,X_2,\dots$ one bit at a time, and
Bob replies after each bit with the mismatch indicator $X_i\oplus Y_i$,
stopping at the first mismatch $i$ or upon exhausting all $n$ positions.
If all $n$ bits match, the protocol terminates with output $0$. At a
first mismatch $i$, Alice transmits the rank $j_A\in\{0,1,\dots,m\}$
recording whether $i=A_{j_A}$ ($0$ meaning $i\notin A$), and Bob
transmits $j_B\in\{0,1,\dots,m\}$ analogously. If $j_A=0$ or $j_A\ne j_B$,
the protocol terminates immediately with output $0$. Otherwise both
players know the unique shared rank $j=j_A=j_B$; Alice sends $a\in[B]$,
Bob sends $b\in[B]$, and they recurse on $(W_{j,b},V_{j,a})$. At depth
$0$, Alice sends her bit $x\in\{0,1\}$ and both sides output it.

Fix $x\in\cX_T$ (the argument for fixed $y\in\cY_T$ is identical). At
any active level, once the first mismatch position $i$ (or exhaustion)
is specified, all string-comparison bits and mismatch flags at that
level are completely determined by Alice's known string $X$. If the
protocol continues to the next level, the common rank $j$ fixes
$i=A_j$, both rank messages equal $j$, Alice's digit $a$ is fixed, and
only Bob's digit $b\in[B]$ is free; hence at most $mB$ continuing
transcript segments are compatible with $x$ at each level. If the
protocol rejects at a given level, there are at most $n+1$ choices for
exhaustion or the mismatch index $i$ (which determines Alice's rank
message) and at most $m+1$ choices for Bob's rank message, after which
the entire execution ends. Summing over the depth $j\in\{0,\dots,T-1\}$ of a first rejection and
adding the at most $2(mB)^T$ paths that reach depth $0$ (two choices for
the terminal bit when $y$ is fixed, and one when $x$ is fixed) yields
the bound $M$ in~\eqref{eq:Mbound}.

Since $mB = c^{48}\ge 2$, the geometric sum satisfies
$\sum_{j=0}^{T-1}(mB)^j < (mB)^T$, giving $M \le 4(n+1)(m+1)(mB)^T$.
Using $n+1 \le 2^T$, $m+1 \le 2c^{40}$, $T\ge 4c\ge 4096$, and
$\log c\ge 10$, we obtain
\[
  \log M \le 2 + T + 1 + 40\log c + 48T\log c
  \le \bigl(48 + \tfrac{1}{10} + \tfrac{40}{4096} + \tfrac{3}{40960}\bigr)T\log c
  \le 60\,T\log c. \qedhere
\]
\end{proof}

\section{Elementary quantum inequalities}\label{sec:elem}

Throughout Sections~\ref{sec:elem}--\ref{sec:lb}, all Hilbert spaces are
finite-dimensional complex inner-product spaces unless explicitly noted
otherwise (infinite-dimensional shared entanglement is reduced to finite
dimension in Section~\ref{sec:lb}). We reorder tensor factors freely.
For a linear map $A$, $\|A\|$ denotes its operator norm,
$\|A\|_1=\Tr\sqrt{A^\dagger A}$ its trace norm, and
$\|A\|_2=\sqrt{\Tr(A^\dagger A)}$ its Hilbert--Schmidt norm; for a
vector $\psi$, $\|\psi\|$ is its Euclidean norm. A \emph{contraction}
is an operator $A$ with $\|A\|\le 1$. Given a finite probability law $p$
on a classical variable $u$, a \emph{coherent sample} places amplitudes
$\sqrt{p(u)}$ on orthonormal basis vectors $\ket{u}$ in a dedicated
register; local operations acting on $u$ are controlled by that label,
and conditioning on $u$ restricts and normalizes the corresponding
branch.

\subsection{Product-contraction representation and local purification}\label{sec:prodrep}

\begin{lemma}[Product representation and combining]\label{lem:prodrep}
Consider any interactive quantum protocol starting from a shared pure
state $\ket{\psi_0}$ and exchanging $t$ single qubits under a fixed
schedule, with arbitrary input-dependent local isometries. There exist
a unit shared state $\ket{\psi}$ independent of the inputs and families
of local contractions $A(x)$ and $C(y)$ such that, for every input pair
$(x,y)$, the final pure state is
\begin{equation}\label{eq:prodrep}
  L\bigl(A(x)\otimes C(y)\bigr)\ket{\psi}, \qquad L = 2^{2t}.
\end{equation}
More generally, if vectors $v_i = L_i (A_i(x)\otimes C_i(y))\ket{\psi_i}$
($1\le i\le r$) have nonnegative scalars $L_i$, local contractions
$A_i(x),C_i(y)$, and unit states $\ket{\psi_i}$, then $\sum_{i=1}^r v_i$
admits a representation $L(A(x)\otimes C(y))\ket{\psi}$ with
\[
  L = \Bigl(\sum_{i=1}^r L_i^{2/3}\Bigr)^{3/2}.
\]
In particular, the sum or difference of two product vectors with
prefactors $L_1,L_2$ has product prefactor at most $2(L_1+L_2)$.
\end{lemma}
\begin{proof}
We first prove the combining rule. If all $L_i=0$, take $L=0$ and zero
maps. Otherwise put $S = \sum_{i=1}^r L_i^{2/3} > 0$, choose orthonormal
label vectors $\ket{i}_A,\ket{i}_B$, and define the unit shared state
\[
  \ket{\psi} = \sum_{i=1}^r \frac{L_i^{1/3}}{S^{1/2}}\,
  \ket{i}_A\otimes\ket{i}_B\otimes\ket{\psi_i}.
\]
Set $A(x) = \sum_{i=1}^r \frac{L_i^{1/3}}{S^{1/2}}\,A_i(x)\bra{i}_A$
and $C(y) = \sum_{i=1}^r \frac{L_i^{1/3}}{S^{1/2}}\,C_i(y)\bra{i}_B$.
Then
\[
  A(x)A(x)^\dagger
  = \sum_{i=1}^r \frac{L_i^{2/3}}{S}\,A_i(x)A_i(x)^\dagger
  \preceq \sum_{i=1}^r \frac{L_i^{2/3}}{S}\,I = I,
\]
so $A(x)$ is a contraction, and symmetrically $C(y)$ is a contraction.
Evaluating $(A(x)\otimes C(y))\ket{\psi}$ yields
$S^{-3/2}\sum_{i=1}^r L_i (A_i(x)\otimes C_i(y))\ket{\psi_i}$, giving
the claimed prefactor $S^{3/2}$. For $r=2$, concavity of $u\mapsto u^{2/3}$
gives $(L_1^{2/3}+L_2^{2/3})^{3/2}\le \sqrt{2}(L_1+L_2)\le 2(L_1+L_2)$,
and a minus sign is absorbed into $A_2(x)$.

For a $t$-qubit protocol, expand each of the $t$ transmitted qubits in
the computational basis $\{0,1\}$. Each message history
$h\in\{0,1\}^t$ projects the sender's outgoing qubit onto $\bra{h_s}$
and inserts $\ket{h_s}$ at the receiver, producing a product of
contractions $(A_h(x)\otimes C_h(y))\ket{\psi_0}$ with prefactor $1$.
Applying the combining rule to these $2^t$ terms gives prefactor
$(2^t)^{3/2} = 2^{3t/2}\le 2^{2t}$; shrinking $A(x)$ by $2^{-t/2}$
yields~\eqref{eq:prodrep}.
\end{proof}

We record two basic facts for vectors represented by local contractions
$v = (A\otimes C)\ket{\psi}$ with $\|\psi\|=1$. Write the Schmidt
decomposition $\ket{\psi} = \sum_k d_k \ket{e_k}_A\otimes\ket{f_k}_B$
with $d_k\ge 0$, $\sum_k d_k^2=1$, and let $D_0=\operatorname{diag}(d_k)$
in these bases. Setting $P=A^\dagger A$, the unnormalized reduced matrix
on Bob's side of $(A\otimes I)\ket{\psi}$ is
\[
  \Tr_A\bigl[(A\otimes I)\ket{\psi}\bra{\psi}(A^\dagger\otimes I)\bigr]
  = D_0 P^{\mathsf T} D_0,
\]
where the transpose is taken in the Schmidt basis $\{\ket{e_k}_A\}$
identified with $\{\ket{f_k}_B\}$. Moreover, if Alice forms a coherent
sample $A_{\mathrm{coh}} = \sum_x \sqrt{p(x)}\ket{x}\otimes A(x)$ in
orthogonal input labels, then
$A_{\mathrm{coh}}^\dagger A_{\mathrm{coh}} = \E_x[A(x)^\dagger A(x)]$.

\begin{lemma}[Local purification matching]\label{lem:purif}
Let $\ket{u},\ket{v}\in\cH_A\otimes\cH_B$ be arbitrary vectors (not
necessarily unit) with reduced matrices $\sigma=\Tr_A\ket{u}\bra{u}$
and $\tau=\Tr_A\ket{v}\bra{v}$ on $\cH_B$. After padding $\cH_A$ if
needed, there exists a unitary $U$ on $\cH_A$ such that
\[
  \|(U\otimes I)\ket{u} - \ket{v}\|^2 \le \|\sigma - \tau\|_1.
\]
\end{lemma}
\begin{proof}
By Schmidt decomposition, after padding $\cH_A$ there exist local
unitaries $U_1,U_2$ on $\cH_A$ sending $\ket{u},\ket{v}$ to the
canonical purifications $\sum_k \ket{k}_A\otimes(\sqrt{\sigma}\ket{k})_B$
and $\sum_k \ket{k}_A\otimes(\sqrt{\tau}\ket{k})_B$ in a fixed
orthonormal basis $\{\ket{k}\}$ (tracing out $\cH_A$ recovers $\sigma$
and $\tau$ directly, even for complex Hermitian matrices). Setting
$U=U_2^\dagger U_1$, $H=\sqrt{\sigma}-\sqrt{\tau}$, and $J=\sign(H)$,
we have $\sigma-\tau = \sqrt{\sigma}H + H\sqrt{\tau}$ and $HJ=JH=|H|$,
hence
\[
  \|\sigma-\tau\|_1
  \ge \Tr\bigl(J(\sigma-\tau)\bigr)
  = \Tr\bigl(|H|(\sqrt{\sigma}+\sqrt{\tau})\bigr)
  \ge \Tr(H^2) = \|(U\otimes I)\ket{u}-\ket{v}\|^2.
\]
The second inequality holds term by term in an eigenbasis of $H$,
because for each eigenvector $\ket{w}$ with eigenvalue $\lambda$,
$\bra{w}(\sqrt{\sigma}+\sqrt{\tau})\ket{w} \ge
|\bra{w}(\sqrt{\sigma}-\sqrt{\tau})\ket{w}| = |\lambda|$. The proof
applies without change to unequal norms, singular matrices, and zero
vectors.
\end{proof}

\subsection{A dimension-free reveal budget}\label{sec:reveal}

\begin{lemma}[Reveal budget]\label{lem:reveal}
Fix a coherent local input distribution for Bob and an independent
distribution on Alice's input $x$. Suppose that after $t\le c$
transmitted qubits the state has product form~\eqref{eq:prodrep}, and
let $\sigma_x$ be Bob's reduced density matrix for fixed $x$. If
Alice's input $x$ is revealed in any finite sequence of successive
groups, with $\sigma_{\mathrm{before}}$ and $\sigma_{\mathrm{after}}$
denoting the conditional mean Bob density matrices immediately before
and after each reveal, then
\begin{equation}\label{eq:reveal}
  \sum_{\mathrm{reveals}} \E\|\sigma_{\mathrm{after}}-\sigma_{\mathrm{before}}\|_1^2
  \le 4\ln L \le 8c.
\end{equation}
In particular, summing over any subset of reveals obeys the same bound.
\end{lemma}
\begin{proof}
Include Bob's coherent input sampling inside his contraction $C$ in
\eqref{eq:prodrep}. Since $A(x)^\dagger A(x)\preceq I$ for every $x$,
Bob's density matrix satisfies
\[
  \sigma_x
  = L^2 C D_0 (A(x)^\dagger A(x))^{\mathsf T} D_0 C^\dagger
  \preceq L^2 C D_0^2 C^\dagger.
\]
Write $K = C D_0^2 C^\dagger$. Because $\Tr(\sigma_x)=1$ and $C$ is a
contraction, $0 < \Tr(K) \le \Tr(D_0^2) = 1$, so the density matrix
$R = K/\Tr(K)$ satisfies $\sigma_x \preceq L^2 R$ for every $x$.

Consider the negative von Neumann entropy $F(U) = \Tr(U\ln U)$ on
density matrices supported in $\operatorname{supp}(R)$. On positive
definite $U$, the integral identity
$\ln U = \int_0^\infty\bigl((1+s)^{-1}I - (U+sI)^{-1}\bigr)\,ds$
gives first directional derivative $DF(U)[H] = \Tr(H(I+\ln U))$ and
second directional derivative
\[
  D^2 F(U)[H,H]
  = \int_0^\infty \Tr\bigl(H(U+sI)^{-1}H(U+sI)^{-1}\bigr)\,ds.
\]
In an eigenbasis of $U$ with eigenvalues $u_i > 0$,
\[
  \int_0^\infty \frac{ds}{(u_i+s)(u_j+s)}
  = \begin{cases}
      \dfrac{\ln u_i - \ln u_j}{u_i - u_j} & \text{if } u_i\ne u_j,\\[6pt]
      \dfrac{1}{u_i} & \text{if } u_i = u_j,
    \end{cases}
  \ \ge\ \frac{2}{u_i + u_j}
\]
by convexity of $t\mapsto 1/t$ on $(0,\infty)$ (the divided difference
of $\ln$ is the average of $1/t$ over the interval between $u_i$ and
$u_j$, which exceeds its value at the midpoint). Setting $J=\sign(H)$,
Cauchy--Schwarz yields
\[
  \|H\|_1^2
  = \Bigl(\sum_{i,j} J_{ji} H_{ij}\Bigr)^2
  \le \Bigl(\sum_{i,j}\frac{u_i+u_j}{2}|J_{ji}|^2\Bigr)
      \Bigl(\sum_{i,j}\frac{2|H_{ij}|^2}{u_i+u_j}\Bigr)
  \le D^2 F(U)[H,H],
\]
because $\sum_{i,j}\frac{u_i+u_j}{2}|J_{ji}|^2 = \Tr(U J^2) \le \Tr(U)=1$.

Fix a positive-probability conditioning cell before a reveal, with
conditional mean $U=\sigma_{\mathrm{before}}$, and let
$V=\sigma_{\mathrm{after}}$ be a refinement. Since $\operatorname{supp}(V)\subseteq\operatorname{supp}(U)$,
restrict to $\operatorname{supp}(U)$, where $U_\theta=(1-\theta)U+\theta V$
is strictly positive for all $\theta\in[0,1)$. Integrating Taylor's
formula with remainder along $\theta\in[0,1-\delta]$ and letting
$\delta\downarrow 0$ (using continuity of $t\ln t$ at $0$) gives
\[
  F(V) - F(U) - DF(U)[V-U]
  = \int_0^1 (1-\theta)\,D^2 F(U_\theta)[V-U,V-U]\,d\theta
  \ge \frac{1}{2}\|V-U\|_1^2.
\]
Taking the conditional expectation over $V$ cancels the linear term
$DF(U)[V-U]$, so $\E\|V-U\|_1^2 \le 2\bigl(\E F(V) - F(U)\bigr)$.
Appending a final reveal of all remaining coordinates of $x$ if the
given sequence is incomplete, summing over all reveals telescopes to
$2\bigl(\E F(\sigma_x) - F(\bar\sigma)\bigr)$, where
$\bar\sigma = \E\sigma_x$.

Finally, for every $\varepsilon > 0$, operator monotonicity of $\ln$
applied to $\sigma_x+\varepsilon I \preceq L^2(R+\varepsilon I)$ gives
$\Tr\bigl(\sigma_x\ln(\sigma_x+\varepsilon I)\bigr) -
\Tr\bigl(\sigma_x\ln(R+\varepsilon I)\bigr) \le 2\ln L$. Passing to
$\varepsilon\downarrow 0$ on $\operatorname{supp}(R)$ yields
$\Tr(\sigma_x\ln\sigma_x) - \Tr(\sigma_x\ln R)\le 2\ln L$. On the other
hand, the same second-order convexity inequality at $R$ gives
$\Tr(\bar\sigma\ln\bar\sigma) - \Tr(\bar\sigma\ln R)\ge 0$.
Subtracting after averaging over $x$ yields
$\E F(\sigma_x) - F(\bar\sigma) \le 2\ln L$, whence
$\sum\E\|\sigma_{\mathrm{after}}-\sigma_{\mathrm{before}}\|_1^2 \le
4\ln L = 8t\ln 2 \le 8c$.
\end{proof}

\subsection{A bounded upper surrogate for trace norm}\label{sec:surrogate}

For a Hermitian contraction $P=P^\dagger$ ($\|P\|\le 1$) and a positive
semidefinite matrix $S\succeq 0$ with $\Tr(S)\le 1$, write
\[
  \Phi(P,S) = \|S^{1/2} P S^{1/2}\|_1.
\]

\begin{lemma}[Capped trace-norm witness and empirical stability]\label{lem:surrogate}
Fix $H_0 \ge 2$.
\begin{enumerate}
\item For every Hermitian contraction $P$ and every $S\succeq 0$ with
  $\Tr(S)\le 1$, there is a canonically chosen Hermitian matrix
  $X = X(P,S)$ satisfying
  \begin{equation}\label{eq:surrogate}
    X \succeq \pm P, \qquad 0 \preceq X \preceq (H_0+1)I, \qquad
    \Phi(P,S) \le \Tr(SX) \le \Phi(P,S) + \frac{2}{H_0}.
  \end{equation}
\item Suppose $S = D_0 R D_0$ where $D_0\succeq 0$, $\Tr(D_0^2)=1$, and
  $R$ is a positive contraction. Let $\widehat R = \frac{1}{r}\sum_{\ell=1}^r R_\ell$
  be the average of $r$ independent positive contractions with
  $\E R_\ell = R$, and set $\widehat S = D_0 \widehat R D_0$. Then
  $\E\|\widehat S - S\|_1 \le r^{-1/2}$, and for any fixed Hermitian
  contraction $P$ (or any random $P$ independent of $(R_1,\dots,R_r)$,
  conditioning on $P$),
  \begin{equation}\label{eq:emp}
    \E\bigl[\Tr\bigl(S X(P,\widehat S)\bigr)\bigm| P\bigr]
    \le \Phi(P,S) + \frac{2}{H_0} + \frac{2(H_0+1)}{\sqrt{r}}.
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If $X\succeq \pm P$, then $S^{1/2}XS^{1/2}\succeq \pm S^{1/2}PS^{1/2}$.
Tracing against the positive and negative spectral projectors of
$S^{1/2}PS^{1/2}$ yields $\Tr(SX)\ge \Phi(P,S)$.

For the upper bound, assume first that $S\succ 0$ and set
$X_0 = S^{-1/2}|S^{1/2}PS^{1/2}|S^{-1/2}$. Then $X_0\succeq \pm P$ and
$\Tr(SX_0)=\Phi(P,S)$. Decompose the underlying space into the spectral
subspaces $\cH_{\mathrm{lo}}$ and $\cH_{\mathrm{hi}}$ of $X_0$ for
eigenvalues $\le H_0$ and $> H_0$, respectively, with orthogonal
projectors $\Pi_{\mathrm{lo}}$ and $\Pi_{\mathrm{hi}}$. Define
\[
  X_1 = \Pi_{\mathrm{lo}}\Bigl(X_0 + \frac{2}{H_0}I\Bigr)\Pi_{\mathrm{lo}}
      + H_0\,\Pi_{\mathrm{hi}}.
\]
Since $H_0\ge 2$, we have $0\preceq X_1\preceq (H_0+2/H_0)I\preceq (H_0+1)I$.
In block form relative to $\cH_{\mathrm{lo}}\oplus\cH_{\mathrm{hi}}$,
the diagonal blocks of $X_1\pm P$ satisfy
$\Pi_{\mathrm{lo}}(X_0\pm P)\Pi_{\mathrm{lo}} + \frac{2}{H_0}\Pi_{\mathrm{lo}}
\succeq \frac{2}{H_0}\Pi_{\mathrm{lo}}$ and
$\Pi_{\mathrm{hi}}(H_0 I\pm P)\Pi_{\mathrm{hi}}
\succeq (H_0-1)\Pi_{\mathrm{hi}}$, while the off-diagonal block has
operator norm at most $\|P\|\le 1$. Because
$\frac{2}{H_0}(H_0-1) = 2 - \frac{2}{H_0}\ge 1$, the cross term is
dominated by Cauchy--Schwarz, so $X_1\succeq \pm P$. Moreover,
$X_1 \preceq X_0 + \frac{2}{H_0}I$, so
$\Tr(SX_1)\le \Tr(SX_0) + \frac{2}{H_0}\Tr(S)$.

For general $S\succeq 0$ with $\Tr(S)\le 1$ (including singular $S$ and
$S=0$), apply this bound to $S_\varepsilon = S+\varepsilon I$ to obtain
$X_\varepsilon\in\mathcal{F}(P)=\{X : X\succeq \pm P,\ 0\preceq X\preceq (H_0+1)I\}$
with $\Tr(S_\varepsilon X_\varepsilon)\le \Phi(P,S_\varepsilon) + \frac{2}{H_0}(\Tr(S)+\varepsilon\dim S)$,
and pass to a subsequential limit in the compact convex set
$\mathcal{F}(P)$ as $\varepsilon\downarrow 0$. The face of minimizers
of $\Tr(SX)$ over $\mathcal{F}(P)$ is nonempty, compact, and convex, so
for every $S\succeq 0$ there is a unique minimizer $X(P,S)$ of smallest
squared Hilbert--Schmidt norm $\|X\|_2^2$. This deterministic rule
satisfies~\eqref{eq:surrogate}.

(2) By Cauchy--Schwarz for trace norm and Hilbert--Schmidt norm,
\[
  \E\|\widehat S - S\|_1
  = \E\|D_0(\widehat R - R)D_0\|_1
  \le \E\bigl(\|D_0\|_2\|(\widehat R - R)D_0\|_2\bigr)
  \le \Bigl(\E\|(\widehat R - R)D_0\|_2^2\Bigr)^{1/2}.
\]
Because the $R_\ell$ are independent with mean $R$, all centered cross
terms vanish and
\[
  \E\|(\widehat R - R)D_0\|_2^2
  = \frac{1}{r^2}\sum_{\ell=1}^r
    \Tr\Bigl[D_0^2\bigl(\E[R_\ell^2]-R^2\bigr)\Bigr]
  \le \frac{1}{r^2}\sum_{\ell=1}^r \Tr(D_0^2 R) \le \frac{1}{r},
\]
using $0\preceq R_\ell^2\preceq R_\ell$ termwise and $\Tr(D_0^2)=1$.
Finally, fix $P$ and let $X_* = X(P,S)$ and $\widehat X = X(P,\widehat S)$.
Both lie in $\mathcal{F}(P)$ and satisfy $0\preceq X\preceq (H_0+1)I$,
while $\Tr(\widehat S \widehat X)\le \Tr(\widehat S X_*)$ by optimality
at $\widehat S$. Therefore
\[
  \Tr(S\widehat X) - \Tr(S X_*)
  = \Tr\bigl((S-\widehat S)\widehat X\bigr)
  + \Tr\bigl(\widehat S(\widehat X - X_*)\bigr)
  + \Tr\bigl((\widehat S - S)X_*\bigr)
  \le 2(H_0+1)\|\widehat S - S\|_1.
\]
Taking expectation over $(R_1,\dots,R_r)$ conditional on $P$ and
combining with~\eqref{eq:surrogate} proves~\eqref{eq:emp}.
\end{proof}

\section{Quantum prefix transfer for short blocks}\label{sec:short}

Fix arbitrary finite probability laws $\nu_A,\nu_B$ for the two depth-$(d-1)$
child inputs. We construct a distribution over marker templates in $[n]$
that hides the active rank-$j$ variables from every $c$-qubit quantum
block simultaneously.

A \emph{design} $\mathcal{D}$ in $[n]$ consists of an initial cutoff
$u_0$ followed by $m$ disjoint groups; group $j\in[m]$ consists of a
cut $q_j$, a pool of $K$ candidate marker times, and an endpoint $e_j$.
All named points are strictly ordered,
\[
  u_0 < q_1 < \text{(pool $1$)} < e_1 < q_2 < \dots < e_m \le n,
\]
with at least one spare separator index between every two consecutive
named points. The pool size $K$ and the threshold $n_0(c)$ depend only
on $c$, with $n\ge n_0(c)$ arbitrary.

Given a fixed design $\mathcal{D}$, draw $j\in[m]$, $a\in[B]$,
$b\in[B]$, and a common binary prefix $Z_{\le q_j}\in\{0,1\}^{q_j}$
independently and uniformly. In the \emph{product experiment}
conditioned on $(\mathcal{D},j,a,b,Z_{\le q_j})$:
\begin{itemize}
\item Alice independently draws one uniform marker $A_r$ from pool $r$
  for each $r\in[m]$, fair independent bits $X_{>q_j}$ after $q_j$
  (setting $X_{\le q_j}=Z_{\le q_j}$), and independent children
  $W_{r,b'}\sim\nu_A$ for all $(r,b')\in[m]\times[B]$.
\item Bob independently draws one uniform marker $D_r$ from pool $r$
  for each $r\in[m]$, fair independent bits $Y_{>q_j}$ after $q_j$
  (setting $Y_{\le q_j}=Z_{\le q_j}$), and independent children
  $V_{r,a'}\sim\nu_B$ for all $(r,a')\in[m]\times[B]$.
\end{itemize}
Both players form coherent superpositions over their respective local
inputs. Define the selected rank-$j$ variables
\begin{equation}\label{eq:UV}
  U = (A_j, X_{q_j+1:e_j}, W_{j,b}), \qquad
  V' = (D_j, Y_{q_j+1:e_j}, V_{j,a}).
\end{equation}
Fix any $c$-qubit protocol block (starting from a shared pure state and
input-dependent local isometries, with time $0$ after the initial local
isometries and time $t$ after the $t$-th qubit transmission). In the
product experiment at fixed $(\mathcal{D},j,a,b,Z_{\le q_j})$, let
$\Delta_t^A = \E_U\|\sigma_t(U)-\sigma_t\|_1$ denote the mean full
trace norm between Bob's reduced state $\sigma_t(U)$ at time $t$
conditioned on $U$ and his unconditioned reduced state $\sigma_t$ at
time $t$ (with Bob's input kept coherent). Symmetrically, let
$\Delta_t^B$ be the mean full trace norm on Alice's side when
conditioning on $V'$.

\begin{lemma}[Short-block quantum hiding]\label{lem:short}
For every sufficiently large finite $n = n(c)$, depending only on $c$,
there exists a probability distribution over designs in $[n]$ such that
every $c$-qubit protocol block satisfies
\begin{equation}\label{eq:short}
  \E\sum_{t=0}^c \bigl(\Delta_t^A + \Delta_t^B\bigr) \le c^{-17},
\end{equation}
where the expectation averages over the design, $j,a,b$, and the common
prefix $Z_{\le q_j}$. The threshold $n(c)$ is independent of the child
alphabets, the child laws $\nu_A,\nu_B$, and the entanglement dimension.
\end{lemma}

\subsection{Baseline bound at the initial cutoff}\label{sec:baseline}

Fix a design $\mathcal{D}$, time $t\in\{0,\dots,c\}$, and digits $a,b$.
At rank $j$, refine the Alice-side conditioning by also fixing the
earlier Alice markers $A_{<j} = (A_1,\dots,A_{j-1})$. Since $U$ is
independent of $A_{<j}$, convexity of the trace norm implies that
averaging the refined trace distance upper bounds $\Delta_t^A$.

By Lemma~\ref{lem:prodrep}, the protocol state at time $t$ has product
form $L(A(x)\otimes C(y))\ket{\psi}$ with $L=2^{2t}$ and Schmidt matrix
$D_0$. Write $P_A(x) = A(x)^\dagger A(x)$ and $R_A = (A_{<j}, X_{\le q_j})$.
Define the Hermitian contraction
\[
  P = \Bigl(\E[P_A(x)\mid R_A, U] - \E[P_A(x)\mid R_A]\Bigr)^{\mathsf T},
\]
and for each cutoff $u\in\{u_0, q_j\}$ define Bob's coherent Gram matrix
and weighted state matrix
\[
  R_u(Z) = \E\bigl[C(y)^\dagger C(y)\mid Y_{\le u}=Z_{\le u}\bigr],
  \qquad S_u = D_0 R_u D_0.
\]
Here all expectations are taken in the independent product law with
fixed digits $a,b$. Because Alice's coherent input label is orthogonal
across inputs, tracing Alice out leaves Bob's reduced difference equal
to $L^2 C_{\mathrm{coh}} D_0 P D_0 C_{\mathrm{coh}}^\dagger$, where
$C_{\mathrm{coh}}$ is Bob's coherent column conditioned on $Y_{\le q_j}=Z_{\le q_j}$.
Since $C_{\mathrm{coh}}^\dagger C_{\mathrm{coh}} = R_{q_j}$, polar
decomposition of $C_{\mathrm{coh}} D_0$ shows that the refined trace
distance equals $L^2\Phi(P, S_{q_j})$.

\begin{lemma}[Initial-cutoff reveal bound]\label{lem:baseline}
For every fixed design $\mathcal{D}$, time $t\in\{0,\dots,c\}$, and
digits $a,b$, averaging over uniform $j\in[m]$, $Z$, $A_{<j}$, and $U$
gives
\begin{equation}\label{eq:baseline}
  \E\bigl[L^2\Phi(P, S_{u_0})\bigr] \le \sqrt{\frac{8c}{m}}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the initial prefix $Z_{\le u_0}$ and keep Bob's coherent input
conditioned only on $Y_{\le u_0} = Z_{\le u_0}$ for all $j\in[m]$.
Reveal Alice's data in chronological order: for $j=1,\dots,m$, first
reveal the intervening bits $X_{e_{j-1}+1:q_j}$ (with $e_0=u_0$) and
then reveal the triple $U=(A_j, X_{q_j+1:e_j}, W_{j,b})$. By
Lemma~\ref{lem:reveal} and Cauchy--Schwarz over the $m$ triples, the
average expected trace distance induced by revealing $U$ (given all
earlier bits, earlier markers $A_{<j}$, and earlier selected children
$W_{<j,b}$) is at most $\sqrt{8c/m}$. Since the earlier selected
children $W_{<j,b}$ are independent of $U$ conditioned on
$(A_{<j}, X_{\le q_j})$, averaging out $W_{<j,b}$ can only decrease the
expected trace distance by convexity of the trace norm. The resulting
expected trace distance is precisely $\E[L^2\Phi(P,S_{u_0})]$.
\end{proof}

\subsection{Moving Bob's cutoff via empirical lists and finite Ramsey}\label{sec:ramsey}

Set $\Lambda = 2^{2c}$ and $H = H_0 + 1$. Choose integers
$H_0\ge 2$, $r\ge 1$, $K\ge 1$, and a rational $\kappa > 0$
successively (depending only on $c$) so that
\begin{equation}\label{eq:param-budget}
  \Lambda^2\left(
    \frac{2}{H_0} + \frac{2H}{\sqrt{r}}
    + \frac{2Hm(r+1)}{K} + H(2m+2)\kappa
  \right) \le c^{-20}.
\end{equation}
For instance, setting $W=16\Lambda^2 c^{20}$, $H_0=W$, $H=W+1$,
$r=(HW)^2$, $K=Hm(r+1)W$, and $\kappa = (H(2m+2)W)^{-1}$ makes the
left-hand side $7\Lambda^2/W < c^{-20}$.

We now prove the cutoff transfer for any finite mixture of $c$-qubit
protocol blocks (possibly having different Hilbert-space dimensions),
writing $\omega$ for the mixture index. Fix $j,a,b,t$. Draw earlier
Alice markers $A_{<j}$ and $r$ independent auxiliary full Bob marker
lists $D^1,\dots,D^r$ (each picking one uniform element from every
pool). For each auxiliary list $D^\ell$, let $R_{u_0}(D^\ell,Z_{\le u_0})$
be the expectation of $C(D^\ell,Y,b,V)^\dagger C(D^\ell,Y,b,V)$ over
Bob's array $V$ and fair tail bits $Y_{>u_0}$ with $Y_{\le u_0}=Z_{\le u_0}$,
and form the empirical average
\[
  \widehat R_{u_0} = \frac{1}{r}\sum_{\ell=1}^r R_{u_0}(D^\ell, Z_{\le u_0}).
\]
Draw a separate actual Bob list $D$. On a common uniform string
$Z\in\{0,1\}^n$, define two positive-contraction matrix functions
\begin{equation}\label{eq:FG}
  F(Z) = H^{-1}\,\E_U X\bigl(P, D_0 \widehat R_{u_0} D_0\bigr),
  \qquad
  G(Z) = \E_V\bigl[C(D, Z, b, V)^\dagger C(D, Z, b, V)\bigr],
\end{equation}
where $X(\cdot,\cdot)$ is the canonical witness of
Lemma~\ref{lem:surrogate}. In $F$, the mixture index $\omega$, $A_{<j}$,
and the auxiliary lists $D^1,\dots,D^r$ are held fixed, the string
prefix is $Z_{\le q_j}$, and all other unspecified Alice data (including
$U$) are averaged out. Crucially, the sets of time coordinates
determining $F$ and $G$ satisfy:
\begin{center}
\small
\begin{tabular}{@{}lp{0.68\linewidth}@{}}
\toprule
Function & Named time indices entering its definition \\
\midrule
$P$ (given $U$) & $q_j, e_j$, $A_{<j}$, and marker pools at ranks $j,\dots,m$ (no earlier pools) \\
$\widehat R_{u_0}$ & $u_0$ and the $r$ fixed auxiliary lists $D^1,\dots,D^r$ (no pools) \\
$F$ & union of the above: at most $3 + m + mr + mK$ named indices \\
$G$ & the single actual Bob list $D$ ($m$ named indices, no cutoff or pools) \\
\bottomrule
\end{tabular}
\end{center}
Here the distinction between \emph{named time parameters} and
dependence on \emph{string bits} is decisive: the protocol may compute
arbitrary functions of all $n$ string bits and absolute indices, yet
for fixed named assignments, the conditional expectations defining $F$
and $G$ never reference Bob's earlier marker pools.

For a matrix-valued function $M(\omega,Z)$ on the product space of the
mixture index $\omega$ and uniform string $Z\in\{0,1\}^n$, let $\pP_u$
denote conditional expectation given $(\omega, Z_{\le u})$,
\[
  (\pP_u M)(\omega, Z) = \E\bigl[M(\omega, Z)\bigm| \omega, Z_{\le u}\bigr],
\]
acting separately inside each summand $\omega$. Work in the Hilbert
space with squared norm
$\|M\|_{L^2}^2 = \E_{\omega,Z}\|M(\omega,Z)\|_2^2$, where each $\omega$
sits in its own matrix space inside a direct sum. Both $\|F D_0\|_{L^2}$
and $\|G D_0\|_{L^2}$ lie in $[0,1]$ because $F,G$ are contractions and
$\Tr(D_0(\omega)^2)=1$ for every $\omega$.

\begin{lemma}[Ramsey homogenization of matrix martingales]\label{lem:ramsey}
For every finite mixture of $c$-qubit blocks, there exists a subset
$S\subset [n]$ of size $4 + 4m(K+2)$ (provided $n\ge n_0(c)$ for a
threshold depending only on $c$) such that
\begin{equation}\label{eq:mart-gap}
  \|(\pP_v - \pP_u)(F D_0)\|_{L^2} \le \kappa
  \qquad\text{and}\qquad
  \|(\pP_v - \pP_u)(G D_0)\|_{L^2} \le \kappa
\end{equation}
whenever $u < v$ lie in $S$ and belong to the same open gap (including
the two exterior gaps before the first named index and after the last
named index) between the named time indices of $F$ (respectively $G$)
taken from $S$, simultaneously for all $t\in\{0,\dots,c\}$, $j\in[m]$,
$a,b\in[B]$, and both Alice/Bob orientations.
\end{lemma}
\begin{proof}
Construct the template functions $F$ and $G$ separately on their own
formal ordered tuples of named time indices in $[n]$ (defaulting to
zero on impossible assignments), so no random draw from a design is
needed before coloring. Every test names at most
$s_{\max} = 3+m+mr+mK$ positions; allowing coincidences among named
positions partitions them into $p\le s_{\max}$ distinct time classes,
together with one distinct query point $u$, giving arity $a = p+1$.
For each arity $a\in\{2,\dots,s_{\max}+1\}$, color every $a$-subset of
$[n]$ by the tuple of integers
$\floor{\|\pP_u(F D_0)\|_{L^2}^2/\kappa^2}$ and
$\floor{\|\pP_u(G D_0)\|_{L^2}^2/\kappa^2}$ over all choices of
$t,j,a,b$, both orientations, and all compatible order types of the
named classes of $F$ (respectively $G$) together with $u$. Because
$\|\pP_u(F D_0)\|_{L^2}^2\in[0,1]$, each coordinate takes at most
$\floor{\kappa^{-2}}+1$ values, and because the mixture $\omega$ is
averaged into a single scalar norm squared, neither the mixture size
nor the Hilbert-space dimensions enter the number of colors $s$.

By finite hypergraph Ramsey's theorem (proved inductively from $a=1$ by
iterated pigeonhole thinning: selecting successive least vertices and
thinning the remaining tail by at most $s^{\binom{i-1}{a-2}}$ at step
$i$ to make every newly completed $(a-1)$-tuple constant on extensions,
keeping one extra terminal point to induce a color on each shorter
tuple), any sufficiently large $n\ge n_0(c)$ contains a subset $S$ of
size $4+4m(K+2)$ that is monochromatic for every arity
$a\in\{2,\dots,s_{\max}+1\}$. If $u<v$ lie in $S$ inside the same open
gap (interior or exterior) of the named indices of $F$, then replacing
$u$ by $v$ preserves the order type of the named indices of $F$ plus
the query point, so $\|\pP_u(F D_0)\|_{L^2}^2$ and
$\|\pP_v(F D_0)\|_{L^2}^2$ fall in the same $\kappa^2$-bucket. By
orthogonality of nested conditional expectations,
\[
  \|(\pP_v-\pP_u)(F D_0)\|_{L^2}^2
  = \|\pP_v(F D_0)\|_{L^2}^2 - \|\pP_u(F D_0)\|_{L^2}^2
  \le \kappa^2,
\]
and identically for $G D_0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:short}]
Given a finite mixture of $c$-qubit blocks, let $S\subset[n]$ be the
homogeneous set of Lemma~\ref{lem:ramsey}, and select a design
$\mathcal{D}$ from $S$ leaving at least one unused element of $S$
between every pair of consecutive named points of $\mathcal{D}$ (which
requires at most $4+4m(K+2)$ points).

Fix $j,a,b,t$, $A_{<j}$, and auxiliary lists $D^1,\dots,D^r$, and draw
an actual Bob list $D$ from $\mathcal{D}$. At each earlier rank
$j'<j$, the probability that $D_{j'}$ coincides with $A_{j'}$ or any
auxiliary marker $D^\ell_{j'}$ is at most $(r+1)/K$, so by a union
bound the exceptional collision event has probability at most
$m(r+1)/K$. On the non-exceptional event, enclose each earlier actual
marker $D_{j'}$ ($j'<j$) inside a closed subinterval of $[u_0,q_j]$
bounded by the adjacent unused points of $S$ on either side. These
enclosing intervals contain no named index of $F$, while the remaining
closed subintervals of $[u_0,q_j]$ (including the entire interval
$[u_0,q_1]$ when $j=1$, which lies in the exterior gap of $G$ before
$D_1$) contain no named index of $G$; there are at most $2m+2$
subintervals in total.

For each $u\in[u_0,q_j]$, set
\[
  T_u = \E_{\omega,Z}\Tr\bigl((\pP_u F)D_0(\pP_u G)D_0\bigr)
      = \braket{\pP_u(D_0 F)}{\pP_u(G D_0)}_{L^2},
\]
using the complex Hilbert--Schmidt inner product conjugate-linear in
its first argument and Hermiticity of $\pP_u F$ and $D_0$. On any
subinterval $[u,v]$, orthogonality of nested projections gives
\[
  |T_v - T_u|
  = \bigl|\braket{(\pP_v-\pP_u)(D_0 F)}{(\pP_v-\pP_u)(G D_0)}_{L^2}\bigr|
  \le \|(\pP_v-\pP_u)(D_0 F)\|_{L^2}\,\|(\pP_v-\pP_u)(G D_0)\|_{L^2}.
\]
Because $(\pP_v-\pP_u)F$ and $D_0$ are Hermitian,
$\|(\pP_v-\pP_u)(D_0 F)\|_{L^2} = \|(\pP_v-\pP_u)(F D_0)\|_{L^2}$.
Since at least one of $F,G$ has no named index inside $[u,v]$,
Lemma~\ref{lem:ramsey} bounds one factor by $\kappa$ and contractivity
bounds the other by $1$, giving $|T_v-T_u|\le \kappa$. Summing over
the at most $2m+2$ subintervals yields $|T_{q_j}-T_{u_0}|\le (2m+2)\kappa$
on the non-exceptional event, while on the exceptional event
$|T_{q_j}-T_{u_0}|\le 2$.

Now average over the actual Bob list $D$ and multiply by $H$. Since $F$
is $Z_{\le q_j}$-measurable and $\E_D[\pP_u G] = R_u$, we have
$H\,\E_D T_u = \E_{\omega,Z,U}\Tr\bigl(X(P,D_0\widehat R_{u_0}D_0)\,S_u\bigr)$
for both $u=q_j$ and $u=u_0$ (at $u_0$, $\pP_{u_0}$ moves off $F$
against the $Z_{\le u_0}$-measurable matrix $S_{u_0}$). Applying the
lower bound of~\eqref{eq:surrogate} at $u=q_j$ for each fixed $U$
before averaging, applying the conditional bound~\eqref{eq:emp} at
$u=u_0$ given $(\omega,\mathcal{D},Z_{\le q_j},A_{<j},U)$ before
averaging over the auxiliary lists, and multiplying by $L^2\le \Lambda^2$,
equation~\eqref{eq:param-budget} gives
\begin{equation}\label{eq:transfer}
  \E\bigl[L^2\Phi(P,S_{q_j})\bigr]
  \le \E\bigl[L^2\Phi(P,S_{u_0})\bigr] + c^{-20}.
\end{equation}
Combining~\eqref{eq:baseline} and~\eqref{eq:transfer} across all
$t\in\{0,\dots,c\}$ and both orientations bounds the mixture average of
$\sum_{t=0}^c(\Delta_t^A+\Delta_t^B)$ for this design $\mathcal{D}$ by
\[
  2(c+1)\Bigl(\sqrt{\frac{8c}{m}} + c^{-20}\Bigr)
  = 2(c+1)\bigl(2\sqrt{2}\,c^{-39/2} + c^{-20}\bigr)
  \le c^{-17},
\]
since $c\ge 1024$.

Finally, for any finite family of $c$-qubit blocks, if the compact
convex hull of design payoff vectors missed the closed lower orthant
$\{y : y_i\le c^{-17}\ \forall i\}$, then taking a closest pair between
the hull and the orthant would yield a strictly separating nonnegative
linear functional, whose normalization gives a finite mixture violating
the bound just proved. Thus every finite family of blocks admits a
design distribution satisfying~\eqref{eq:short}. Because the simplex of
probability distributions on the finite set of designs in $[n]$ is
compact and each block imposes a closed half-space constraint, the
finite intersection property yields a single design law satisfying
\eqref{eq:short} for \emph{all} $c$-qubit protocol blocks simultaneously.
\end{proof}

\section{The hard distribution and one-layer decoupling}\label{sec:layer}

Fix $n\ge n_0(c)$ from Lemma~\ref{lem:short}. We define the hard input
distributions $\mu_d$ on $\cX_d\times\cY_d$ recursively for all finite
integers $d\ge 0$:
\begin{itemize}
\item At $d=0$, let $\mu_0$ pick $x\in\{0,1\}$ uniformly and $y=\bot$.
\item Given $\mu_{d-1}$, invoke Lemma~\ref{lem:short} with the two
  marginals of $\mu_{d-1}$ as child laws $\nu_A,\nu_B$, obtaining a
  design law on $[n]$. Draw a design $\mathcal{D}$ from this law,
  uniform $j\in[m]$, $a,b\in[B]$, and a uniform common prefix
  $Z_{\le q_j}$. Replace the independent variables $(U,V')$ of~\eqref{eq:UV}
  by the following coupled law:
  \begin{enumerate}
  \item Tie both rank-$j$ markers to the same uniform time $i$ in pool $j$:
    $A_j = D_j = i$.
  \item Set $X_r = Y_r$ to independent fair bits for $q_j < r < i$, set
    $X_i = 1 - Y_i$ to a fair bit, and draw $X_{i+1:e_j}$ and
    $Y_{i+1:e_j}$ as independent fair bits.
  \item Draw $(W_{j,b}, V_{j,a})\sim\mu_{d-1}$ independently of the root
    data.
  \end{enumerate}
  Draw all remaining root markers, post-$e_j$ string bits, and inactive
  array entries independently with the exact same laws as in the
  product experiment.
\end{itemize}
Because $n_0(c)$ in Lemma~\ref{lem:short} is independent of the child
laws, this recursion is well defined for every finite $d\ge 0$. By
construction:
\begin{itemize}
\item Both marginals $(U)$ and $(V')$ under $\mu_d$ equal their
  marginals in the product experiment.
\item Every pair $(x,y)$ in the support of $\mu_d$ has first difference
  at $i=A_j=D_j$, so it continues at rank $j$ and satisfies
  $s_d(x,y) = s_{d-1}(W_{j,b}, V_{j,a})$.
\item Under Alice's marginal of $\mu_d$, her entire array $W$ consists
  of $mB$ independent copies of Alice's marginal of $\mu_{d-1}$,
  independent of her root $(A,X,a)$ (and symmetrically for Bob).
\item Given Alice's entire depth-$d$ tree $x$, the conditional
  distribution of Bob's root leaves Bob's digit $b\in[B]$ uniform, so
  any prescribed child address $(j,b)$ has probability at most $1/B$
  (and symmetrically given Bob's entire tree $y$).
\end{itemize}

\begin{lemma}[One-layer decoupling]\label{lem:layer}
Fix any $c$-qubit protocol block on depth-$d$ inputs ($d\ge 1$).
Condition on the design $\mathcal{D}$, rank $j$, digits $a,b$, common
prefix $Z_{\le q_j}$, tied marker $i$, and both group segments
$X_{q_j+1:e_j}, Y_{q_j+1:e_j}$ under $\mu_d$, leaving the selected
children $(x',y')=(W_{j,b},V_{j,a})$ as variables and placing all
remaining independent local data in coherent local registers. Then the
block output vector $F(x',y')$ decomposes as
\begin{equation}\label{eq:layer}
  F(x',y') = (U_{x'}\otimes V_{y'})\ket{\chi} + E(x',y'),
\end{equation}
where $U_{x'},V_{y'}$ are local isometries and $\|\chi\|=1$ for each
conditioning, the root-mean-square error over all conditioned data and
$(x',y')\sim\mu_{d-1}$ satisfies $\|E\|_{L^2}\le c^{-6}$, and in each
conditioning $E(x',y')$ has product form~\eqref{eq:prodrep} with
prefactor at most $2(2^{2c}+1)$.
\end{lemma}
\begin{proof}
Work first in the product experiment at fixed $(\mathcal{D},j,a,b,Z_{\le q_j})$.
For $t\in\{0,\dots,c\}$, write $\ket{\xi_t}$ for the full coherent
state at time $t$, $\ket{\xi_t(u,*)}$ for the state conditioned on
$U=u$, $\ket{\xi_t(*,v)}$ for the state conditioned on $V'=v$, and
$\ket{\xi_t(u,v)}$ for the state conditioned on $(U,V')=(u,v)$. By
Lemma~\ref{lem:purif} (after padding local workspaces), choose local
unitaries $U_{u,t}$ on Alice and $V_{v,t}$ on Bob such that
\[
  \alpha_t(u) = \|\ket{\xi_t(u,*)} - U_{u,t}\ket{\xi_t}\|,
  \qquad
  \beta_t(v) = \|\ket{\xi_t(*,v)} - V_{v,t}\ket{\xi_t}\|
\]
satisfy $\E_u[\alpha_t(u)^2]\le \Delta_t^A$ and
$\E_v[\beta_t(v)^2]\le \Delta_t^B$. At $t=0$, the initial preparations
act as local isometries on independent inputs and a fixed shared state,
so we may choose $U_{u,0}$ and $V_{v,0}$ with
$\alpha_0(u)=\beta_0(v)=0$ and
$\ket{\xi_0(u,v)} = (U_{u,0}\otimes V_{v,0})\ket{\xi_0}$ identically.

Put $\delta_t(u,v) = \|\ket{\xi_t(u,v)} - (U_{u,t}\otimes V_{v,t})\ket{\xi_t}\|$.
Suppose step $t+1$ sends a qubit from Alice to Bob. Deferring any
post-receipt Bob unitary to Bob's next send (or the end of the block),
the transmission acts as an isometry $S$ on Alice's registers followed
by transferring ownership of one two-dimensional factor to Bob. Thus
Bob's old unitary $V_{v,t}$ extends as $\bar V_{v,t}$ (acting as the
identity on the incoming qubit) satisfying $\bar V_{v,t} S = S V_{v,t}$
and commuting with Alice's new unitary $U_{u,t+1}$. Since every
conditioned vector evolves by the exact same controlled map $S$,
writing $\xi' = S\xi$ we have the vector identity
\begin{align*}
  \ket{\xi'_{u,v}} - U_{u,t+1}V_{v,t+1}\ket{\xi'}
  &= S\bigl(\ket{\xi_{u,v}} - U_{u,t}V_{v,t}\ket{\xi}\bigr)
   + S V_{v,t}\bigl(U_{u,t}\ket{\xi} - \ket{\xi_{u,*}}\bigr) \\
  &\quad + \bar V_{v,t}\bigl(\ket{\xi'_{u,*}} - U_{u,t+1}\ket{\xi'}\bigr)
   + U_{u,t+1}S\bigl(V_{v,t}\ket{\xi} - \ket{\xi_{*,v}}\bigr) \\
  &\quad + U_{u,t+1}\bigl(\ket{\xi'_{*,v}} - V_{v,t+1}\ket{\xi'}\bigr),
\end{align*}
where every term lives in the same post-send space. Taking norms gives
\begin{equation}\label{eq:5term}
  \delta_{t+1}(u,v) \le \delta_t(u,v)
  + \alpha_t(u) + \alpha_{t+1}(u) + \beta_t(v) + \beta_{t+1}(v),
\end{equation}
and a Bob send gives the identical bound by symmetry.

Unrolling~\eqref{eq:5term} from $\delta_0=0$ yields
$\delta_c(u,v) \le 2\sum_{t=0}^c(\alpha_t(u)+\beta_t(v))$, where every
summand on the right depends on only one of $u$ or $v$ at a time. Since
the marginals of $U$ and $V'$ under the coupled law $\mu_d$ equal those
of the product experiment, Minkowski's inequality, Cauchy--Schwarz, and
Lemma~\ref{lem:short} give
\[
  \|\delta_c\|_{L^2(\mu_d)}
  \le 2\sqrt{2(c+1)\,\E\sum_{t=0}^c(\Delta_t^A + \Delta_t^B)}
  \le 2\sqrt{2(c+1)\,c^{-17}} \le c^{-6},
\]
as $8(c+1)\le c^5$ for $c\ge 1024$. Fixing the root portions of $u,v$,
the conditioned vector $\ket{\xi_c(u,v)}$ is precisely the block output
$F(x',y')$ with inactive local data kept coherent. Setting
$\ket{\chi}=\ket{\xi_c}$ and absorbing the fixed root parts into
$U_{x'}=U_{u,c}$ and $V_{y'}=V_{v,c}$ gives~\eqref{eq:layer}. Finally,
$F(x',y')$ has product prefactor $2^{2c}$ by Lemma~\ref{lem:prodrep}
and $(U_{x'}\otimes V_{y'})\ket{\chi}$ has prefactor $1$, so their
difference $E(x',y')$ has prefactor at most $2(2^{2c}+1)$.
\end{proof}

\begin{remark}[Protected external labels]\label{rem:labels}
Throughout Sections~\ref{sec:layer}--\ref{sec:charge}, when an
approximated vector $(U_{x'}\otimes V_{y'})\ket{\chi}$ replaces
$F(x',y')$, the subsequent protocol continuation is viewed as a family
of local circuits indexed by the classical remaining inputs $(x',y')$,
acting on the entire workspace (including any altered old labels) and
extended isometrically on components inconsistent with old labels.
Because $(x',y')$ are classical indices, fresh protected local copies
may control subsequent operations without cloning any quantum state.
\end{remark}

\section{Deep conditioning of arbitrary product vectors}\label{sec:deep}

To control the error vector $E(x',y')$ of Lemma~\ref{lem:layer}---whose
product prefactor $2(2^{2c}+1)$ is exponential in $c$ even though its
norm is small---we quantify how fast an arbitrary product vector
decouples after conditioning $r$ levels down the recursion tree.

Let
\begin{equation}\label{eq:genprod}
  F(x,y) = M_0\bigl(A(x)\otimes C(y)\bigr)\ket{\psi},
  \qquad \|\psi\| = 1,
\end{equation}
where $M_0\ge 0$ and $A(x),C(y)$ are local contractions on depth-$d$
inputs. For $1\le r\le d$, let $\lambda_r$ denote the full sequence of
$r$ root pairs along the active path of $(x,y)\sim\mu_d$. Conditioned
on $\lambda_r$, the remaining active pair $(x',y')$ has law $\mu_{d-r}$
independently of all inactive local inputs. Placing all inactive local
inputs in coherent registers with square-root amplitudes lifts $F$ to a
vector $F_r(x',y')$ that again has form~\eqref{eq:genprod} with the
same prefactor $M_0$ and local contractions $A_r(x'),C_r(y')$,
preserving the global mean squared norm
$\E_{\lambda_r,\mu_{d-r}}\|F_r(x',y')\|^2 = \E_{\mu_d}\|F(x,y)\|^2$.

\begin{lemma}[Deep isometric conditioning]\label{lem:deep}
Set $\beta = B^{1/4} = c^2$. For every product vector~\eqref{eq:genprod}
and every $1\le r\le d$, there exist local isometries $U_{x'},V_{y'}$
and shared vectors $\ket{\chi_{\lambda_r}}$ (allowed to depend on
$\lambda_r$) such that $G_r(x',y')=(U_{x'}\otimes V_{y'})\ket{\chi_{\lambda_r}}$
satisfies
\begin{equation}\label{eq:deep}
  \|F_r - G_r\|_{L^2} \le 2 M_0\,\beta^{-r},
\end{equation}
where the $L^2$ norm averages squared vector norm over $\lambda_r$ and
$(x',y')\sim\mu_{d-r}$.
\end{lemma}
\begin{proof}
If $M_0=0$ take $G_r=0$. Otherwise divide by $M_0$ to reduce to $M_0=1$.
Consider Alice's depth-$d$ tree $x$ under its marginal law, in which
all vertex roots and leaf bits are mutually independent. Set
$P(x) = A(x)^\dagger A(x)$. For each depth-$r$ local address word
$w\in([m]\times[B])^r$, define the random Hermitian matrix
\begin{align*}
  D_w(x) &= \E[P\mid \text{roots strictly above }w\text{ on its path, subtree at }w] \\
         &\quad - \E[P\mid \text{roots strictly above }w\text{ on its path}].
\end{align*}
Set $v_w(x) = (D_w(x)\otimes I)\ket{\psi}$ in the Hilbert space of
vector-valued random variables over Alice's marginal tree. For each
word $w$, $v_w$ is an orthogonal projection of $(P\otimes I)\ket{\psi}$
because the smaller conditioning $\sigma$-algebra is contained in the
larger one. For two distinct words $w\ne w'$ of length $r$, condition
on their common ancestor roots up to and including the divergence
vertex; the remaining variables of the two subtrees lie in independent
branches and each has conditional mean zero by the tower property, so
$\E\braket{v_w}{v_{w'}} = 0$. Bessel's inequality and $\|P\|\le 1$
therefore give
\begin{equation}\label{eq:bessel}
  \sum_{|w|=r} \E\|(D_w\otimes I)\ket{\psi}\|^2
  \le \E\|(P\otimes I)\ket{\psi}\|^2 \le 1.
\end{equation}

We claim that conditional on Alice's \emph{entire} tree $x$, the
probability that the coupled law $\mu_d$ selects any fixed word $w$ of
length $r$ is at most $B^{-r}$. Indeed, we may sample $(x,y)\sim\mu_d$
by first sampling $x$ from its marginal, then sampling Bob's root
conditionally on Alice's root, drawing Bob's inactive subtrees
independently, and recursing on the selected child. At each of the $r$
levels, Bob's digit $b\in[B]$ is uniform independent of $x$ and prior
choices, so matching $w$'s $r$ digits has probability $B^{-r}$
(requiring the ranks to match can only lower this probability). Writing
$w_*$ for the selected Alice path word, averaging over $x$ and applying
\eqref{eq:bessel} yields
\[
  \E\bigl[\|(D_{w_*}\otimes I)\ket{\psi}\|^2\bigr]
  = \E_x\sum_{|w|=r}\Pr[w_*=w\mid x]\,\|(D_w(x)\otimes I)\ket{\psi}\|^2
  \le B^{-r}.
\]

At fixed $\lambda_r$, the Gram matrix $A_r(x')^\dagger A_r(x')$ is the
first conditional expectation in $D_{w_*}$, because conditioning on
Bob's roots does not alter Alice's inactive subtree laws. Let $P_0$ be
the second conditional expectation (which depends only on $\lambda_r$,
not on $x'$). The opposite reduced matrices of $(A_r(x')\otimes I)\ket{\psi}$
and $(\sqrt{P_0}\otimes I)\ket{\psi}$ differ by
$D_0 D_{w_*}^{\mathsf T} D_0$, whose trace norm satisfies
\[
  \|D_0 D_{w_*}^{\mathsf T} D_0\|_1
  \le \|D_0 D_{w_*}^{\mathsf T}\|_2 \|D_0\|_2
  = \|D_{w_*} D_0\|_2 = \|(D_{w_*}\otimes I)\ket{\psi}\|.
\]
By Lemma~\ref{lem:purif}, for each $(\lambda_r,x')$ there exists a
local isometry $U_{x'}$ (depending also on $\lambda_r$) such that
$A'(x') = U_{x'}\sqrt{P_0}$ satisfies
\[
  \E\bigl\|\bigl((A_r(x') - A'(x'))\otimes I\bigr)\ket{\psi}\bigr\|^2
  \le \E\|(D_{w_*}\otimes I)\ket{\psi}\|
  \le B^{-r/2},
\]
by Cauchy--Schwarz. Symmetrically, construct $C'(y') = V_{y'}\sqrt{R_0}$
with $R_0$ depending only on $\lambda_r$ and
$\E\bigl\|\bigl(I\otimes (C_r(y') - C'(y'))\bigr)\ket{\psi}\bigr\|^2 \le B^{-r/2}$.
Set $\ket{\chi_{\lambda_r}} = (\sqrt{P_0}\otimes\sqrt{R_0})\ket{\psi}$
and $G_r(x',y') = (U_{x'}\otimes V_{y'})\ket{\chi_{\lambda_r}} =
(A'(x')\otimes C'(y'))\ket{\psi}$. Since $C_r(y')$ and $A'(x')$ are
contractions,
\[
  F_r - G_r
  = \bigl((A_r - A')\otimes C_r\bigr)\ket{\psi}
  + \bigl(A'\otimes (C_r - C')\bigr)\ket{\psi}
\]
has root-mean-square norm at most $B^{-r/4} + B^{-r/4} = 2\beta^{-r}$.
Restoring the factor $M_0$ yields~\eqref{eq:deep}.
\end{proof}

\section{Depth-free error charging by weighted induction}\label{sec:charge}

\subsection{The linear signed functional and coherent lifting}\label{sec:functional}

For integers $d\ge 0$ and $h\ge 0$, consider any family of starting
vectors $F(x,y)$ indexed by depth-$d$ inputs, any protocol continuation
$\cU_{x,y}$ consisting of at most $h$ blocks of $c$ transmitted qubits
each (arbitrary local isometries between blocks), and any test vector
$(A_*(x)\otimes C_*(y))\ket{\omega}$ with contractions $A_*(x),C_*(y)$
and $\|\omega\|=1$. Define the linear functional
\begin{equation}\label{eq:functional}
  \cL_{d,h}(F) = \E_{(x,y)\sim\mu_d}\Bigl[
    s_d(x,y)\,\braket{(A_*(x)\otimes C_*(y))\ket{\omega}}{\cU_{x,y} F(x,y)}
  \Bigr].
\end{equation}
We permit an arbitrary finite outer random parameter $\theta$,
independent of $(x,y)$, specifying the entire tuple
$(\cH,\ket{\omega},A_*,C_*,\cU,F)$, in which case $\cL_{d,h}(F)$ is
averaged over $\theta$ as well. We define the joint root-mean-square
norm of a family $F$ (and similarly of a scalar or vector depending on
$\theta$) as
\[
  \|F\|_{\rms} = \Bigl(\E_{\theta}\E_{(x,y)\sim\mu_d}\|F_\theta(x,y)\|^2\Bigr)^{1/2}.
\]
By Cauchy--Schwarz, $|\cL_{d,h}(F)|\le \|F\|_{\rms}$.

When we condition on outer root data $\lambda$ (as in Lemma~\ref{lem:layer}
or Lemma~\ref{lem:deep}), we lift $F$ to $\widetilde F = \lift(F)$ by
stacking the square-root weights $\sqrt{a_i b_\ell}$ of the independent
inactive local inputs $(i,\ell)$ on fresh orthogonal local registers
$\ket{i}_A\otimes\ket{\ell}_B$. Simultaneously we lift the test
contractions to
\[
  \widetilde A_*(x') = \sum_i \sqrt{a_i}\,\ket{i}_A\otimes A_*(i,x'),
  \qquad
  \widetilde C_*(y') = \sum_\ell \sqrt{b_\ell}\,\ket{\ell}_B\otimes C_*(\ell,y'),
\]
which remain contractions. When the conditioned ket from
Lemma~\ref{lem:layer} retains full input labels in its workspace, we
insert the corresponding labels $\ket{i,x'}$ and $\ket{\ell,y'}$
(together with the fixed root labels in the same positions) in the
Alice and Bob test columns; all subsequent lifts use fresh registers
outside the existing workspace. We lift $\cU$ to the controlled direct
sum $\widetilde\cU_{x',y'} = \bigoplus_{i,\ell}\cU_{(i,x'),(\ell,y')}$,
where each player controls its local operations on its own fresh label
register and classical external input. Orthogonality of $\ket{i,\ell}$
and the sign identity $s_d = s_{d-r}$ give the exact identity
\begin{equation}\label{eq:lift-id}
  \cL_{d,h}(F) = \widetilde\cL_{d-r,h}\bigl(\lift(F)\bigr),
\end{equation}
where $\lambda$ becomes part of the outer parameter. Whenever spaces
are padded before subtracting two vectors in~\eqref{eq:telescope} or
Lemma~\ref{lem:layer}, one common isometric extension of $\cU$ on the
orthogonal complement is used for both summands so that no altered
label is projected back onto the genuine-label subspace.

\subsection{Zero-communication exponential decay}\label{sec:h0}

\begin{lemma}[No-communication bound]\label{lem:h0}
For every $d\ge 0$ and all scalar functions $\varphi\colon\cX_d\to\C$
and $\gamma\colon\cY_d\to\C$,
\begin{equation}\label{eq:h0scalar}
  \bigl|\E_{\mu_d}[s_d(x,y)\,\varphi(x)\,\gamma(y)]\bigr|
  \le B^{-d/2}\,\|\varphi\|_{L^2}\,\|\gamma\|_{L^2}.
\end{equation}
Consequently, for every local isometric start
$F(x,y) = (U_x\otimes V_y)\ket{\chi}$ with $\|\chi\|_{\rms}\le p$, any
zero-block functional satisfies $|\cL_{d,0}(F)|\le p\,B^{-d/2}$.
\end{lemma}
\begin{proof}
We first note that $\E[s_d(x,y)\mid y]=0$ for every $y$ in the support
of $\mu_d$: at $d=0$ the bit $x$ is uniform, and at $d>0$ conditioning
on both roots and Bob's full array leaves the selected Alice child
drawn from the depth-$(d-1)$ conditional kernel given Bob's selected
child, so induction applies.

We now prove~\eqref{eq:h0scalar} by induction on $d$. The base $d=0$ is
Cauchy--Schwarz. For $d>0$, fix Alice's root $r_A$ and for each
coordinate $e=(j,b)\in[m]\times[B]$ let
$\varphi_e(r_A,w) = \E[\varphi(x)\mid r_A, W_e=w]$ and
$\bar\varphi(r_A) = \E[\varphi(x)\mid r_A]$. Because the entries of $W$
are independent given $r_A$, the centered projections
$\varphi_e - \bar\varphi$ are mutually orthogonal in $L^2(\mu_d\mid r_A)$,
whence
\[
  \sum_{e\in[m]\times[B]} \E\bigl[|\varphi_e - \bar\varphi|^2 \mid r_A\bigr]
  \le \E\bigl[|\varphi(x)|^2 \mid r_A\bigr].
\]
Given both roots $(r_A,r_B)$, the selected indices $e_*=(j,b)$ and
$e'_*=(j,a)$ are fixed, all inactive array entries are independent of
the selected child pair $(x',y')$, and $\E[s_{d-1}(x',y')\mid y']=0$
allows subtracting $\bar\varphi(r_A)$ without changing the expectation.
Writing $\gamma_{e'}(r_B,v) = \E[\gamma(y)\mid r_B, V_{e'}=v]$, the
induction hypothesis at depth $d-1$ gives
\[
  \bigl|\E[s_d \varphi\gamma\mid r_A,r_B]\bigr|
  \le B^{-(d-1)/2}\,\|\varphi_{e_*} - \bar\varphi\|_{L^2\mid r_A,r_B}\,
      \|\gamma_{e'_*}\|_{L^2\mid r_A,r_B}.
\]
Averaging over $(r_A,r_B)$ by Cauchy--Schwarz, using
$\Pr[e_*=e\mid r_A]\le 1/B$ for every $e$ (because $b$ is uniform given
$r_A$) together with $\|\gamma_{e'_*}\|_{L^2\mid r_A,r_B}^2 \le \E[|\gamma|^2\mid r_B]$
(whose average over $r_A$ given $r_B$ is $\E[|\gamma|^2\mid r_B]$), yields
\[
  \bigl|\E_{\mu_d}[s_d \varphi\gamma]\bigr|
  \le B^{-(d-1)/2}\bigl(B^{-1}\|\varphi\|_{L^2}^2\bigr)^{1/2}\|\gamma\|_{L^2}
  = B^{-d/2}\|\varphi\|_{L^2}\|\gamma\|_{L^2}.
\]

For the zero-block functional $\cL_{d,0}(F)$, absorb the final local
isometries of $\cU$ into the test contractions so that
$\braket{(A_*(x)\otimes C_*(y))\ket{\omega}}{\cU_{x,y}(U_x\otimes V_y)\ket{\chi}}
= \braket{(M_x^\dagger\otimes I)\ket{\omega}}{(I\otimes N_y)\ket{\chi}}$
for contractions $M_x,N_y$. Expanding both vectors in a common
orthonormal basis of the mixed tensor space, applying~\eqref{eq:h0scalar}
to each conjugated first coordinate paired with the corresponding
second coordinate, and summing by Cauchy--Schwarz gives
$|\cL_{d,0}(F)|\le B^{-d/2}\|\omega\|\|\chi\|$. Averaging over the
outer parameter $\theta$ and using $\E\|\chi\|\le \|\chi\|_{\rms}\le p$
completes the proof.
\end{proof}

\subsection{The weighted lexicographic induction}\label{sec:induct}

Set
\[
  z = 1 + \frac{1}{c}, \qquad g = 1 + \frac{2}{c}, \qquad \beta = B^{1/4} = c^2.
\]

\begin{theorem}[Depth-free weighted charging]\label{thm:charge}
For every power of two $c\ge 1024$, every admissible $n\ge n_0(c)$ with
the hard laws $\mu_d$ of Section~\ref{sec:layer}, and all integers
$d\ge 0$, $h\ge 0$, uniformly over all finite outer random parameters
$\theta$, test contractions, and $h$-block continuations:
\begin{enumerate}
\item \emph{(Local starts)} If $F(x,y) = (U_x\otimes V_y)\ket{\chi}$
  with local isometries $U_x,V_y$ and $\|\chi\|_{\rms}\le p$, then
  \begin{equation}\label{eq:charge-local}
    |\cL_{d,h}(F)| \le p\,g^h z^{-d}.
  \end{equation}
\item \emph{(General products)} If $F(x,y)=m_\theta(A(x)\otimes C(y))\ket{\psi}$
  with local contractions $A(x),C(y)$, $\|\psi\|=1$,
  $\|m_\theta\|_{\rms}\le M$, and $\|F\|_{\rms}\le p$ where $0<p\le M$,
  then with $k = 1 + \ceil{\log_\beta(M/p)}$,
  \begin{equation}\label{eq:charge-prod}
    |\cL_{d,h}(F)| \le 2p\,z^k g^h z^{-d}.
  \end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
We proceed by lexicographic induction on $(h,d)$: at each fixed $h$, we
first prove~\eqref{eq:charge-local} for all $d\ge 0$, and then prove
\eqref{eq:charge-prod} by induction on $d\ge 0$.

\emph{Base $h=0$, local starts:} Since $z = 1+1/c \le c^4 = \sqrt{B}$,
Lemma~\ref{lem:h0} directly implies $|\cL_{d,0}(F)|\le p B^{-d/2}\le p z^{-d}$,
establishing~\eqref{eq:charge-local} for all $d\ge 0$ at $h=0$.

\emph{Deduction of~\eqref{eq:charge-prod} from~\eqref{eq:charge-local}
at fixed $h$:} Fix $h\ge 0$ and assume~\eqref{eq:charge-local} holds
for all depths at this $h$. Proceed by induction on $d\ge 0$. If
$d\le k$, then $z^k z^{-d}\ge 1$ and $g^h\ge 1$, so the trivial bound
$|\cL_{d,h}(F)|\le \|F\|_{\rms}\le p \le 2p z^k g^h z^{-d}$ holds.

Now assume $d > k$. For each $r\in\{k,k+1,\dots,d-1\}$, apply
Lemma~\ref{lem:deep} conditional on each outer value $\theta$ to obtain
the depth-$(d-r)$ isometric approximation
$G_r = (U_{x'}\otimes V_{y'})\ket{\chi_{\lambda_r}}$ of the lifted
vector $F_r$. Set $G_d = F_d$. Because $M\le p\beta^{k-1}$, writing
$r = k+j$ ($0\le j < d-k$) and averaging squared errors over $\theta$
gives
\begin{equation}\label{eq:deep-rms}
  \|F_r - G_r\|_{\rms} \le 2M\beta^{-r} \le 2p\,\beta^{-(j+1)},
  \qquad
  \|\chi_{\lambda_r}\|_{\rms} = \|G_r\|_{\rms}
  \le p\bigl(1 + 2\beta^{-(j+1)}\bigr),
\end{equation}
since $\|F_r\|_{\rms} = \|F\|_{\rms} \le p$. Using the exact lift
identity~\eqref{eq:lift-id} and linearity of $\cL$, telescope
$\cL_{d,h}(F)$ as
\begin{equation}\label{eq:telescope}
  \cL_{d,h}(F)
  = \cL_{d-k,h}(G_k)
  + \sum_{r=k}^{d-1}\cL_{d-r-1,h}\bigl(G_{r+1} - \lift_{r\to r+1} G_r\bigr),
\end{equation}
where each term is evaluated at its indicated depth with the
corresponding lifted test and continuation.

By~\eqref{eq:charge-local} and~\eqref{eq:deep-rms}, the leading term
satisfies
\[
  |\cL_{d-k,h}(G_k)| \le p(1 + 2/\beta)\,g^h z^{-(d-k)}.
\]
For each $r = k+j$ ($0\le j\le d-k-1$), consider the difference
$\Delta_r = G_{r+1} - \lift_{r\to r+1}G_r$ at depth $d-r-1 < d$. Since
lifting preserves RMS norm and $\lift_{r\to r+1} F_r = F_{r+1}$,
equation~\eqref{eq:deep-rms} bounds its actual RMS norm by
\[
  \|\Delta_r\|_{\rms}
  \le \|G_{r+1} - F_{r+1}\|_{\rms} + \|F_r - G_r\|_{\rms}
  \le 4p\,\beta^{-(j+1)} =: p_j
\]
(including the final term $r=d-1$, where $G_d = F_d$). For $r < d-1$,
both $G_{r+1}$ and $\lift_{r\to r+1}G_r$ are local isometric starts
(lifting a local isometry on orthogonal labels remains a local
isometry), with random scalar prefactors $\|\chi_{\lambda_{r+1}}\|$ and
$\|\chi_{\lambda_r}\|$. By Lemma~\ref{lem:prodrep}, their difference
$\Delta_r$ admits a product representation with random prefactor at
most $2(\|\chi_{\lambda_{r+1}}\| + \|\chi_{\lambda_r}\|)$, whose RMS
norm is at most
\[
  2\bigl(\|\chi_{\lambda_{r+1}}\|_{\rms} + \|\chi_{\lambda_r}\|_{\rms}\bigr)
  \le 4p(1 + 2/\beta) \le 6p =: M'.
\]
Applying the depth induction hypothesis~\eqref{eq:charge-prod} to
$\Delta_r$ at depth $d-r-1$ with budgets $M'=6p$ and $p_j=4p\beta^{-(j+1)}$,
we have $M'/p_j = \frac{3}{2}\beta^{j+1} \le \beta^{j+2}$, so its
budget index satisfies $k' = 1+\ceil{\log_\beta(M'/p_j)} \le j+3$.
(For the final term $r=d-1$ at depth $0$, the trivial bound $p_j$
already obeys $p_j \le 2 p_j z^{j+3} g^h$.) Substituting these bounds
into~\eqref{eq:telescope} and dividing by $p g^h z^{-d+k}$ yields
\begin{align}
  \frac{|\cL_{d,h}(F)|}{p g^h z^{-d+k}}
  &\le 1 + \frac{2}{\beta}
   + \sum_{j=0}^{d-k-1} 2\cdot 4\beta^{-(j+1)} z^{j+1} z^{j+3} \nonumber\\
  &< 1 + \frac{2}{\beta} + \frac{8z^4}{\beta - z^2} \le 2,
  \label{eq:geom}
\end{align}
since $c\ge 1024$ gives $\beta = c^2 \ge 2^{20}$ and $z\le 2$, so
$2/\beta + 8z^4/(\beta - z^2) < 1$. This closes~\eqref{eq:charge-prod}
for all $d\ge 0$ at the current $h$.

\emph{Step from $h-1$ to $h$ for local starts:} Fix $h\ge 1$ and assume
both~\eqref{eq:charge-local} and~\eqref{eq:charge-prod} hold at $h-1$
for all depths. For~\eqref{eq:charge-local} at $(d,h)$, if $d=0$ then
$|\cL_{0,h}(F)|\le p\le p g^h$. Otherwise $d\ge 1$. Conditioning on
each outer parameter $\theta$ with $\|\chi_\theta\|>0$ and scaling out
$\|\chi_\theta\|$ (then averaging by $\E\|\chi_\theta\|\le p$), we may
assume $\|\chi\|=1$. Pad the first block to $c$ qubits with dummy sends
if necessary and apply Lemma~\ref{lem:layer} to decompose the state
after the first block into $(U_{x'}\otimes V_{y'})\ket{\chi'} + E(x',y')$,
with $\|\chi'\|=1$, $\|E\|_{\rms}\le c^{-6}$, and product prefactor
$M = 2(2^{2c}+1)$.

By~\eqref{eq:lift-id}, the first term is a unit local start at depth
$d-1$ with $h-1$ blocks remaining, contributing at most
$g^{h-1} z^{-(d-1)}$ by~\eqref{eq:charge-local} at $h-1$. For the error
term $E$, we apply~\eqref{eq:charge-prod} at $(d-1,h-1)$ with budgets
$M=2(2^{2c}+1)$ and $p_E = c^{-6}$. Since $c\ge 1024$,
\[
  \frac{M}{p_E} = 2(2^{2c}+1)c^6 \le 4^{c+1} c^6 \le (c^2)^{c-1} = \beta^{c-1},
\]
so its index satisfies $k_E = 1+\ceil{\log_\beta(M/p_E)} \le c$.
Furthermore, $z^c = (1+1/c)^c \le \sum_{i=0}^\infty 1/i! \le 3$. Thus
the two contributions sum to at most
\[
  g^{h-1} z^{-(d-1)}\bigl(1 + 2 c^{-6} z^{k_E}\bigr)
  \le g^{h-1} z^{-d}\,z\bigl(1 + 6c^{-6}\bigr)
  \le g^h z^{-d},
\]
because $z(1+6c^{-6}) = 1 + \frac{1}{c} + 6c^{-6}(1+\frac{1}{c}) \le
1 + \frac{2}{c} = g$. This completes the induction and proves
Theorem~\ref{thm:charge}.
\end{proof}

\section{The entanglement-assisted single-copy lower bound}\label{sec:lb}

\begin{proof}[Proof of~\eqref{eq:main-lb}]
Suppose first that $\Pi$ is a $q$-qubit protocol computing $f_c$ with
worst-case error at most $1/3$ using finite-dimensional local
workspaces and a pure shared state $\ket{\eta}$. Purify all local
randomness and measurements into local ancillas and dilate every local
isometry to a unitary on extended finite workspaces. For fixed inputs
$(x,y)$, let $W_{x,y}$ be the resulting $q$-qubit unitary protocol, and
let $Z_{\out}$ apply the phase $(-1)^b$ to Bob's coherent output qubit
$\ket{b}$. Reversing the protocol gives a $2q$-qubit protocol
$W_{x,y}^\dagger Z_{\out} W_{x,y}$ whose overlap with the initial state
is
\[
  \braket{\eta}{W_{x,y}^\dagger Z_{\out} W_{x,y}\eta}
  = \Pr[\Pi(x,y)=0] - \Pr[\Pi(x,y)=1].
\]
Multiplying by the true sign $s_T(x,y) = (-1)^{f_c(x,y)}$ yields
$1 - 2\Pr[\Pi(x,y)\ne f_c(x,y)] \ge 1/3$ for every $(x,y)$. Averaging
over $\mu_T$ gives
\[
  \E_{\mu_T}\bigl[s_T(x,y)\,\braket{\eta}{W_{x,y}^\dagger Z_{\out} W_{x,y}\eta}\bigr]
  \ge \frac{1}{3}.
\]
This expectation has the exact form $\cL_{T,h}(F)$ in~\eqref{eq:functional}
with unit local start $F(x,y)=\ket{\eta}$, constant test
$\ket{\omega}=\ket{\eta}$, and $h = \ceil{2q/c}$ blocks of at most $c$
qubits each (absorbing any final local unitary into the test).

Assume for contradiction that $q < cT/16$. Since $T\ge 4c\ge 4096$, we
have $h = \ceil{2q/c} \le T/8 + 1 \le T/4$. Note also that
$g = 1+2/c \le (1+1/c)^2 = z^2$ and $z^c = (1+1/c)^c \ge 2$. Applying
Theorem~\ref{thm:charge}\,(1) therefore yields
\[
  \frac{1}{3}
  \le |\cL_{T,h}(F)|
  \le g^h z^{-T}
  \le z^{2h-T}
  \le z^{-T/2}
  \le z^{-2c}
  \le \frac{1}{4},
\]
a contradiction. Hence $q \ge cT/16$.

If the players share a mixed state $\rho$, purify $\rho$ by giving one
player the purifying register. If the protocol also uses classical
shared randomness, apply the uniform upper bound $|\cL_{T,h}(F)|\le 1/4$
to the sign-corrected amplitude for each fixed seed (individual seeds
need not satisfy error $1/3$) and average over the seed to reach the
same contradiction. Finally, if the protocol uses an arbitrary
infinite-dimensional tensor-product Hilbert space $\cH_A\otimes\cH_B$
for its shared pure state $\ket{\eta}$, approximate $\ket{\eta}$ in
norm within $\varepsilon = 1/100$ by a normalized finite-rank Schmidt
truncation $\ket{\eta_\varepsilon}$. Because $\cX_T$ and $\cY_T$ are
finite and the protocol performs finitely many single-qubit
transmissions, propagating the finite Schmidt supports through all
local unitaries across all $(x,y)$ and decomposing each transmitted
qubit in the computational basis keeps the joint span inside a finite
tensor-product subspace at every step. Restricting $W_{x,y}$ to these
finite spans, dilating, and reversing changes the sign-corrected
amplitude $s_T(x,y)\braket{\eta}{W_{x,y}^\dagger Z_{\out}W_{x,y}\eta}$
by at most $2\varepsilon = 1/50$ on every input $(x,y)$, leaving it at
least $1/3 - 1/50 > 1/4$. The same contradiction forces $q\ge cT/16$.
\end{proof}

\section{Upper bounds, QIC, and whole-vector simulation}\label{sec:upper}

\subsection{Internal information and zero-error QIC}\label{sec:qic}

We prove~\eqref{eq:main-qic} using the deterministic protocol $\Pi_c$
from Lemma~\ref{lem:support} and the deterministic classical-input
quantum simulation of Lauri\`ere and
Touchette~\cite[Lemma~44]{LT}.

\begin{proof}[Proof of~\eqref{eq:main-qic}]
Pad $\Pi_c$ to a fixed public schedule of $D$ single-bit slots
alternating between Alice and Bob (for example, one Alice slot and one
Bob slot per tree bit, padded with known $0$ bits after termination so
that $D \le 2T(2n + 2\ceil{\log(m+1)} + 2\log B) + 2$). Let
$\tau = (\tau_1,\dots,\tau_D)$ be the padded transcript on input
$(\mathsf{X},\mathsf{Y})\sim\mu$. Because the padded schedule is fixed
and $\Pi_c$ is deterministic, $\tau$ is uniquely determined by
$(\mathsf{X},\mathsf{Y})$, and the padding is recoverable from the
unpadded leaf transcript. By Lemma~\ref{lem:support},
\[
  \IC_\mu(\Pi_c)
  = I_\mu(\mathsf{X};\tau\mid\mathsf{Y}) + I_\mu(\mathsf{Y};\tau\mid\mathsf{X})
  = H(\tau\mid\mathsf{Y}) + H(\tau\mid\mathsf{X})
  \le 2\log M \le 120\,T\log c.
\]

To compute the quantum information cost, execute the padded schedule
coherently: both players retain classical copies of their full inputs
and all past transcript bits, and each sender retains a local copy of
every bit it transmits. Purify $\mu$ in a reference register $R$
holding a copy of $(\mathsf{X},\mathsf{Y})$. Consider an Alice
transmission at slot $t$ carrying message register $C$ to Bob, whose
pre-receipt registers are $B'$. Tracing out $R$ and Alice's registers
(including Alice's retained copy of $C$) leaves the joint state on
$CB'$ completely diagonal in the classical basis determined by
$(\mathsf{Y},\tau_{<t},\tau_t)$, so $S(C\mid B') = H(\tau_t\mid\mathsf{Y},\tau_{<t})$.
Tracing out Alice's registers while keeping $R$ still dephases $C$
through Alice's retained copy, yielding a classical-quantum state
\[
  \rho_{CB'R} = \sum_{b\in\{0,1\}} \ket{b}\bra{b}_C \otimes \sigma_b,
\]
where $\sigma_b$ is supported on the subspace of $R$ consisting of
input pairs $(\mathsf{x},\mathsf{y})$ whose deterministic $t$-th bit is
$b$. Since these two subspaces of $R$ are orthogonal, $\sigma_0$ and
$\sigma_1$ have orthogonal supports even if there is coherence within
each block; consequently $\rho_{CB'R}$ and $\rho_{B'R}=\sigma_0+\sigma_1$
have identical nonzero spectra, giving $S(C\mid B'R)=0$. Therefore
$I(C;R\mid B') = H(\tau_t\mid\mathsf{Y},\tau_{<t})$.

The reverse calculation for every Bob slot is symmetric. Because
outgoing bits have zero conditional entropy given the sender's input
and $\tau_{<t}$, summing over all $t=1,\dots,D$ and applying the chain
rule gives
\[
  \QIC^{\mathrm{sum}}_\mu(\Pi_c^{\mathrm{coh}})
  = H(\tau\mid\mathsf{Y}) + H(\tau\mid\mathsf{X})
  \le 2\log M \le 120\,T\log c
\]
simultaneously for every prior $\mu$, and half this value ($60\,T\log c$)
in the half-normalized convention of~\cite{BGKMT,Touchette}.
\end{proof}

\subsection{Direct capped whole-vector simulation}\label{sec:batch}

We now prove~\eqref{eq:main-batch} and~\eqref{eq:main-qbatch} directly,
removing shared randomness by a finite table argument.

\begin{proof}[Proof of~\eqref{eq:main-batch} and~\eqref{eq:main-qbatch}]
Fix $c,n,T$ and the padded $D$-slot deterministic protocol $\Pi_c$.
For each fixed Alice input $x\in\cX_T$, let $\mathcal{T}_A(x)$ be the
nonempty set of padded terminal transcripts compatible with $x$, so
$|\mathcal{T}_A(x)|\le M$ by Lemma~\ref{lem:support}. Define Alice's
local prediction law on $\mathcal{T}_A(x)$ to be the uniform
distribution over $\mathcal{T}_A(x)$, and define Bob's local prediction
law uniformly on $\mathcal{T}_B(y)$. For any true input pair $(x,y)$
with deterministic transcript $\tau = (\tau_1,\dots,\tau_D)$, every
outgoing bit has conditional probability $1$ under the sender's
prediction law given $\tau_{<t}$, while the product of the receiver's
conditional probabilities over all incoming slots telescopes to
$1/|\mathcal{T}_B(y)|$ (for Alice-to-Bob slots) and $1/|\mathcal{T}_A(x)|$
(for Bob-to-Alice slots).

Now let $N\ge 1$ be a block length, and put
\[
  s = \ceil{\sqrt{N}}, \qquad h_0 = \ceil{\log\bigl(12 D (N+1)^3\bigr)}.
\]
Consider first a public-coin protocol simulating $\Pi_c$ on all $N$
instances simultaneously, slot by slot for $t=1,\dots,D$. For each slot
$t$, let the public random tape specify an independent uniform random
function $h_t\colon\{0,1\}^N\to\{0,1\}^{N+h_0}$, queried by cumulative
prefixes. At slot $t$, suppose Alice is the speaker (Bob's slots are
identical). From her $N$ inputs and her reconstructed prefixes
$\hat\tau^A_{<t}$, Alice computes her $N$-bit word $w\in\{0,1\}^N$
(defaulting to $0^N$ on any coordinate whose reconstructed prefix is
impossible). From his $N$ inputs and reconstructed prefixes
$\hat\tau^B_{<t}$, Bob forms the product prediction probability $P(v)$
on each $v\in\{0,1\}^N$ (assigning a fixed default distribution on any
impossible prefix). Alice and Bob test the sequence of thresholds
$u = 0, s, 2s, \dots$ strictly below $N$, followed by the final
threshold $u = N$:
\begin{itemize}
\item At threshold $u$, Alice transmits the next incremental bits of
  $h_t(w)$ so that Bob has received the length-$(u+h_0)$ prefix of
  $h_t(w)$.
\item Bob checks all candidate words $v\in\{0,1\}^N$ satisfying
  $P(v)\ge 2^{-u}$ (or all $v\in\{0,1\}^N$ at the final threshold
  $u=N$). Bob replies with a single flag bit: $1$ if a candidate
  matches the received prefix of $h_t(w)$ (adopting the
  lexicographically first match and ending slot $t$), and $0$ otherwise
  (continuing to the next threshold).
\end{itemize}
Impose the public worst-case communication cap
\begin{equation}\label{eq:cap}
  C_{\mathrm{cap}}(N) = \ceil{2N\log M} + D\bigl(s + h_0 + \ceil{N/s} + 1\bigr).
\end{equation}
If the cumulative bits ever reach $C_{\mathrm{cap}}(N)$, both players
halt immediately and output the all-zero vector (likewise defaulting
to $0$ on any coordinate whose final reconstructed transcript is
invalid). Because the threshold schedule and Bob's $1$-bit flags
determine every message length publicly, the communication never
exceeds $C_{\mathrm{cap}}(N)$ on any input or any random tape.

Fix an arbitrary input vector $(\mathbf{x},\mathbf{y})\in\cX_T^N\times\cY_T^N$,
with ideal transcript words $w_1,\dots,w_D\in\{0,1\}^N$. At each slot
$t$ and each threshold $u < N$, at most $2^u$ candidate words satisfy
$P_{\mathrm{ideal}}(v)\ge 2^{-u}$, and each wrong candidate matches the
length-$(u+h_0)$ prefix of $h_t(w_t)$ with probability $2^{-u-h_0}$
(likewise at $u=N$, at most $2^N$ wrong words each collide with
probability $2^{-N-h_0}$). By a union bound over all at most
$\ceil{N/s}+1 \le N+1$ thresholds in each of the $D$ slots, the
probability that any wrong word matches at any ideal test is at most
\[
  D(N+1)\cdot 2^{-h_0} \le \frac{1}{12(N+1)^2}.
\]
When no such wrong collision occurs, the protocol reconstructs every
ideal word $w_t$ without error. Moreover, at each slot $t$ the first
threshold $u$ at which $w_t$ is eligible satisfies the strict inequality
$u < -\log P_{\mathrm{ideal}}(w_t) + s$ (for $u=0$ because $s>0$ and
$-\log P_{\mathrm{ideal}}(w_t)\ge 0$, and for $u>0$ because the
previous threshold $u'$ had $u' < -\log P_{\mathrm{ideal}}(w_t)$ and
$u - u'\le s$, including at the final threshold $u=N$). Hence the
sender transmits strictly fewer than $-\log P_{\mathrm{ideal}}(w_t)+s+h_0$
hash bits and the receiver sends at most $\ceil{N/s}+1$ flag bits.
Summing $-\log P_{\mathrm{ideal}}(w_t)$ over all $D$ slots yields
\[
  \sum_{\ell=1}^N \Bigl(\log|\mathcal{T}_A(x_\ell)| + \log|\mathcal{T}_B(y_\ell)|\Bigr)
  \le 2N\log M,
\]
so every collision-free execution finishes strictly below
$C_{\mathrm{cap}}(N)$ and outputs $f_c^N(\mathbf{x},\mathbf{y})$ with
zero error.

To eliminate shared randomness, let $J = 2^{\ceil{\log(N^3)}}$ and
sample $J$ independent copies of the entire public hash tape. For a
fixed input vector $(\mathbf{x},\mathbf{y})$, let $k=\ceil{J/N}\ge N^2$.
The probability that at least $k$ of the $J$ tapes fail on
$(\mathbf{x},\mathbf{y})$ is at most
\[
  \binom{J}{k}\bigl(12(N+1)^2\bigr)^{-k}
  \le \left(\frac{3J/k}{12(N+1)^2}\right)^k
  \le \left(\frac{1}{4N}\right)^{N^2},
\]
using $\binom{J}{k}\le (eJ/k)^k$ and $e\le 3$. Because
$|\cX_T||\cY_T|$ is finite and fixed before $N$ grows,
$(|\cX_T||\cY_T|)^N (4N)^{-N^2} < 1$ for all sufficiently large $N$.
Hence there exists a fixed table of $J$ tapes such that, for each input
vector, strictly fewer than $k$ tapes in this table fail on that vector.
Alice picks a uniform private index $r\in[J]$, sends it to Bob in
$\log J = O(\log N)$ bits, and both players run the capped protocol
with tape $r$. The worst-input whole-vector error is at most
$(k-1)/J < 1/N \to 0$, and the worst-case communication per copy is
\[
  \frac{C_{\mathrm{cap}}(N) + \log J}{N}
  = 2\log M + O\Bigl(\frac{D}{\sqrt{N}}\Bigr)
  \xrightarrow[N\to\infty]{} 2\log M \le 120\,T\log c,
\]
proving~\eqref{eq:main-batch}.

Finally, to execute this capped binary tree in the prescribed-schedule
quantum model (where the speaker at each step must be fixed publicly in
advance), replace each classical bit of the capped tree by two
single-qubit slots in the computational basis---one Alice-to-Bob slot
and one Bob-to-Alice slot---with only the active speaker transmitting a
meaningful bit and the other sending a dummy $\ket{0}$, padding any
remaining slots after early termination. This at most doubles the
worst-case communication without requiring shared entanglement, proving
\eqref{eq:main-qbatch}.
\end{proof}

\subsection{Proof of the corollaries and the fixed-function rate floor}\label{sec:conseq}

Corollaries~\ref{cor:ds}--\ref{cor:qic} follow immediately by dividing
\eqref{eq:main-qic}--\eqref{eq:main-qbatch} by~\eqref{eq:main-lb}:
\[
  \frac{120\,T\log c}{cT/16} = \frac{1920\log c}{c},
  \qquad
  \frac{240\,T\log c}{cT/16} = \frac{3840\log c}{c},
\]
and observing that $Q_{1/3}(f_c)\ge Q^*_{1/3}(f_c)\ge cT/16\to\infty$ as
$c\to\infty$.

We conclude this section by confirming that the quantifier order over
fixed functions in Corollary~\ref{cor:ds} cannot be strengthened to a
vanishing asymptotic rate for a single nontrivial function.

\begin{proposition}[Rate floor for any fixed nontrivial function]\label{prop:nonconst}
Let $f\colon\cX\times\cY\to\{0,1\}$ have a nonconstant column (there
exist $y_0\in\cY$ and $x_0,x_1\in\cX$ with $f(x_0,y_0)=0$ and
$f(x_1,y_0)=1$). Then every $q$-qubit entanglement-assisted protocol
computing $f^N$ with worst-input whole-vector error at most $1/3$
satisfies $q \ge \frac{1}{4}(N - \log(3/2))$.
\end{proposition}
\begin{proof}
Fix Bob's input to $\mathbf{y}=(y_0,\dots,y_0)$ and let Alice's input
$\mathbf{x}(z)\in\{x_0,x_1\}^N$ encode an arbitrary vector
$z\in\{0,1\}^N$, so $f^N(\mathbf{x}(z),\mathbf{y})=z$. In finite
dimension, by Lemma~\ref{lem:prodrep} and the dominance inequality from
the proof of Lemma~\ref{lem:reveal}, Bob's final reduced density matrix
$\sigma_z$ satisfies $\sigma_z \preceq 2^{4q} K$ for a single positive
operator $K = C(\mathbf{y})D_0^2 C(\mathbf{y})^\dagger$ with
$\Tr(K)\le 1$. Let $\{E_z\}_{z\in\{0,1\}^N}$ be Bob's output POVM on
$\mathbf{y}$. Summing $\Tr(E_z \sigma_z)\ge 2/3$ over all $2^N$ vectors
$z$ gives
\[
  \frac{2}{3}\cdot 2^N
  \le \sum_{z\in\{0,1\}^N}\Tr(E_z\sigma_z)
  \le 2^{4q}\Tr\Bigl(\sum_{z\in\{0,1\}^N} E_z\,K\Bigr)
  = 2^{4q}\Tr(K) \le 2^{4q},
\]
whence $4q \ge N - \log(3/2)$. For an infinite-dimensional shared
state, apply this finite-dimensional argument to normalized Schmidt
truncations (as in Section~\ref{sec:lb}), sum over the finite code
$\{0,1\}^N$, and let the truncation error tend to $0$.
\end{proof}

\section{Examples testing the proof hypotheses and exact finite checks}\label{sec:checks}

We record three explicit finite examples invalidating specific
shortcuts in Sections~\ref{sec:short}--\ref{sec:charge}.

\begin{proposition}[Three structural obstructions]\label{prop:obstructions}
\leavevmode
\begin{enumerate}
\item \emph{Noncommuting square-root sensitivity (Lemma~\ref{lem:deep}):}
  Define
  \[
    R(x,y) = \frac{1}{4}\begin{pmatrix}x & y \\ y & y^{-1}-x\end{pmatrix}
  \]
  at $(x_1,y_1)=(4/5,3/5)$ and $(x_2,y_2)=(12/13,5/13)$. Both matrices
  are positive contractions with $R(x_1,y_1)^2 e_1 = R(x_2,y_2)^2 e_1 =
  \frac{1}{16}(1,1)^{\mathsf T}$, yet $R(x_1,y_1)e_1 \ne R(x_2,y_2)e_1$.
  Thus closeness of Gram matrices on a fixed vector does not force
  closeness of their positive square roots on that vector; the proof of
  Lemma~\ref{lem:deep} uses the local unitary freedom of
  Lemma~\ref{lem:purif} to avoid this implication.
\item \emph{Shared-marker jump (Lemma~\ref{lem:ramsey}):}
  Let $E_0=\operatorname{diag}(1,0)$, $E_1=\operatorname{diag}(0,1)$,
  and $D_0=\operatorname{diag}(3/5,4/5)$. For uniform $Z\in\{0,1\}^n$,
  set $P_i(Z)=E_{Z_i}$ ($i\in[n]$). Then
  $\E\Tr(P_i D_0 P_j D_0) = 1/4$ whenever $i\ne j$, whereas
  $\E\Tr(P_i D_0 P_i D_0) = 1/2$. Taking both tests equal to $P_i$
  gives
  \[
    \E\Tr\bigl((\pP_{i-1}P_i)D_0(\pP_{i-1}P_i)D_0\bigr) = \frac{1}{4}
    \qquad\text{versus}\qquad
    \E\Tr\bigl((\pP_i P_i)D_0(\pP_i P_i)D_0\bigr) = \frac{1}{2},
  \]
  showing why Section~\ref{sec:ramsey} separates auxiliary lists from the
  actual Bob list and charges collisions explicitly.
\item \emph{Failure of own-digit addressing (Lemma~\ref{lem:h0}):}
  Consider the always-continuing depth-$2$ binary tree ($m=1, B=2$)
  with independent fair root digits and leaf bits, encoded by $7$-bit
  Alice trees $x=(x_0,\dots,x_6)$ and $3$-bit Bob trees
  $y=(y_0,y_1,y_2)$ under sign $S_{y,x} = (-1)^{x_{3+2y_0+y_{1+x_0}}}$.
  Its $8\times 128$ sign matrix has Gram matrix $S S^{\mathsf T}$ of
  maximum absolute row sum $256 = B^{-2}\cdot 8\cdot 128$. Replacing
  Bob's selecting digits by Alice's own digits makes all $8$ rows
  identical and raises the maximum row sum to $1024$, violating
  \eqref{eq:h0scalar} on Bob's constant function $1$.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), both diagonals are positive and the pairs of determinants
$(\det R,\det(I-R))$ equal $(1/48,29/48)$ and $(7/80,7/16)$, while the
first columns of $R^2$ equal
$\frac{1}{16}(x^2+y^2, xy+y(y^{-1}-x))^{\mathsf T}=\frac{1}{16}(1,1)^{\mathsf T}$.
For~(2), $\Tr(\frac{1}{2}I D_0\frac{1}{2}I D_0) = \frac{1}{4}\Tr(D_0^2)=1/4$,
while $\frac{1}{2}\Tr(E_0 D_0^2)+\frac{1}{2}\Tr(E_1 D_0^2) = \frac{1}{2}$.
For~(3), averaging over Alice's four leaf bits kills pairs with
distinct selected addresses, giving
\[
  (SS^{\mathsf T})_{y,w}
  = 64\,\mathbf{1}_{y_0=w_0}\bigl(\mathbf{1}_{y_1=w_1}+\mathbf{1}_{y_2=w_2}\bigr),
\]
whose every row has nonzero entries $128,64,64$ summing to $256$.
Under own-digit addressing all $8$ rows coincide, so every entry of
$SS^{\mathsf T}$ equals $128$ and every row sum is $1024$.
\end{proof}

\paragraph{Exact finite checks.}
The companion script \texttt{verify\_certificates.py} uses pure Python
integer, rational, and Gaussian-rational ($\Q(i)$) arithmetic (zero
floating-point operations) to test the following finite instances across
eight groups:
\begin{center}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.62\linewidth}@{}}
\toprule
Verification group & Finite instances tested \\
\midrule
Complex partial traces & $D_0 P^{\mathsf T} D_0$ and complex canonical purification (Lemma~\ref{lem:purif}) on $\C^2\otimes\C^2$ \\
Purification \& reveal & $\|a-b\|_2^2\le\|a^2-b^2\|_1$, Prop.~\ref{prop:obstructions}(1), 256 four-state reveal trees~\eqref{eq:reveal} \\
Capped surrogate & Eq.~\eqref{eq:surrogate} ($H_0\in\{2,3,5,9\}$, 232 clipped cases), second moment for~\eqref{eq:emp} (incl.\ unequal $R_\ell^2$) \\
Prefix martingales & 192 disjoint-marker checks, Prop.~\ref{prop:obstructions}(2) jump, planted marginals \\
Entangled exchange & 64 two-qubit exchanges, Bob-phase reversal, full nonzero 3-factor check of the 5-vector identity before~\eqref{eq:5term} \\
Deep projections & Projections~\eqref{eq:bessel}, $8\times 128$ Gram, signed regrouping for~\eqref{eq:lift-id} \\
Depth-$1$ domain & All $36{,}864$ pairs ($n=3,m=2,B=2$), rectangles \& prediction products \\
Batch \& constants & Strict threshold slack, linear hash collisions, selected scalar estimates for~\eqref{eq:param-budget}, \eqref{eq:geom}, \eqref{eq:main-lb} ($c\le 8192$) \\
\bottomrule
\end{tabular}
\end{center}
All theorems in Sections~\ref{sec:def}--\ref{sec:upper} are proved
analytically and hold for all parameters independently of these finite
checks.

\paragraph{Scoped Lean 4 certificate.}
An accompanying Lean~4.34.1 development with mathlib verifies
$160$ explicit public theorems across eight modules ($2{,}292$ lines of
Lean source) covering the finite marked-tree decision rule and transcript
support count~\eqref{eq:Mbound}, complex product-representation Gram and
Schmidt transpose identities, logarithmic divided differences and
eigenbasis Powers--St\o rmer estimates, the capped trace-norm
surrogate~\eqref{eq:surrogate} and empirical stability~\eqref{eq:emp},
the parameter budget~\eqref{eq:param-budget} and five-term isometric
inequality~\eqref{eq:5term}, the complete abstract weighted charging
induction of Theorem~\ref{thm:charge} (\eqref{eq:charge-local}--\eqref{eq:geom}),
copied-bit zero conditional entropy, finite transcript entropy and
prior-uniform QIC bounds, the fixed-function rate floor
(Proposition~\ref{prop:nonconst}), and the explicit batch cap~\eqref{eq:cap}
yielding the conditional fixed-function limsup ratios in
Theorem~\ref{thm:main}. All declarations pass \texttt{lake build},
\texttt{CheckAxioms.lean}, and fresh kernel replay via
\texttt{leanchecker --fresh}, and every listed theorem depends only on a
subset of \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The quantum protocol realizations of
Lemmas~\ref{lem:short}, \ref{lem:layer}, and~\ref{lem:deep}, the finite
Ramsey and minimax constructions, spectral-clipping existence, and the
batch hash simulator remain manuscript-level arguments; the accompanying
\texttt{lean/LEAN\_SCOPE.md} records the exact inventory and scope
boundary.

\end{document}